\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath,bm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{xcolor,graphicx,booktabs,array,tabularx}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{placeins,needspace,etoolbox}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\definecolor{deepblue}{RGB}{0,74,133}
\definecolor{rust}{RGB}{165,54,22}
\definecolor{teal}{RGB}{0,107,88}
\usepackage{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black,
 pdfauthor={Matthew Can and Mark M. Wilde},
pdftitle={Eigenvalue counts and the limits of ordinary Petz recovery},
pdfsubject={When does a small loss of relative entropy guarantee accurate recovery?},
pdfkeywords={Petz recovery, quantum relative entropy, fidelity, data processing, conditional mutual information}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ketbra}[2]{\lvert #1\rangle\!\langle #2\rvert}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\trnorm}[1]{\left\|#1\right\|_1}
\newcommand{\hsnorm}[1]{\left\|#1\right\|_2}
\newcommand{\N}{\mathcal N}
\newcommand{\R}{\mathcal R}
\newcommand{\D}{D}
\newcommand{\dd}{\mathrm d}
\newcommand{\C}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\DeclareMathOperator{\Rea}{Re}


\allowdisplaybreaks[1]\widowpenalty=10000\clubpenalty=10000
\title{\textbf{Eigenvalue counts and the limits\\[3pt]
of ordinary Petz recovery}}
\author{Matthew Can \qquad Mark M.\ Wilde\\[6pt]
 {\small\itshape School of Electrical and Computer Engineering}\\
 {\small\itshape Cornell University, Ithaca, New York 14850, USA}\\[2pt]
 {\small\href{mailto:mmc347@cornell.edu}{mmc347@cornell.edu}}, \small\href{mailto:wilde@cornell.edu}{wilde@cornell.edu}}
\date{December 17, 2026}
\begin{document}
\maketitle
\begin{abstract}
If a quantum channel preserves the finite relative entropy of two states, the Petz channel recovers both exactly. Does a small loss guarantee accurate recovery? Consider a measurement of whether a system occupies a level that is empty in the target state. The measurement leaves the target unchanged. Yet if we discard the outcome and apply the ordinary Petz channel for a suitable reference state, nearly all the population moves into that level. As the number of levels grows, both the loss of relative entropy and the recovery fidelity tend to zero. The same limits are possible for two full-rank states. To bound the recovery error for any channel, we count the distinct positive eigenvalues of the target input and of the reference output. We prove that the infidelity is at most the loss times the sum of these counts. This bound has the optimal leading constant. A similar failure occurs when we use a quantum memory to recover one of two classical registers. Both their conditional mutual information given the memory and the fidelity of the joint state after Petz recovery can tend to zero.
\end{abstract}

\clearpage
\begingroup
\fontsize{10.5}{12.2}\selectfont
\setlength{\parskip}{0pt}
\makeatletter
\patchcmd{\l@section}{1.0em}{0.55em}{}{}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:introduction}
\subsection{Background and motivation}
Suppose that we prepare a quantum system in one of two states and send it through a noisy channel. Can we reverse the action of the channel on both states without knowing which one was prepared? To rule out such a reversal, it suffices to show that the noise makes the two states less distinguishable. No further processing can undo this loss.

Quantum relative entropy is particularly useful for answering this question. Its data processing inequality implies that a channel cannot increase the relative entropy of two states \citep{Lindblad1975,Uhlmann1977}. Petz proved a converse statement \citep{Petz1986,Petz1988}. Whenever the channel preserves their finite relative entropy, we can recover both states exactly. Furthermore, we can construct the recovery channel from the noisy channel and just one of the two states, which we call the reference state.

In this paper, we ask whether a small decrease in relative entropy guarantees that this particular recovery channel performs well. To see why the choice of recovery channel matters, consider an ideal projective measurement of whether a system occupies a specified level. We discard the outcome, leaving coherences among the other levels intact. If the state of interest has no population in that level, we can recover it perfectly by doing nothing. The same measurement can destroy coherences in the reference state, and the Petz channel has to restore them. We construct examples in which the Petz channel recovers the reference state exactly and moves nearly all of the population of the other state into the initially unoccupied level. The loss of relative entropy can be arbitrarily small in these examples.

To state the problem precisely, let $\rho$ and $\sigma$ be states of a finite-dimensional system $A$, with $\supp\rho\subseteq\supp\sigma$, and let $\N\colon A\to B$ be a quantum channel. We take $\sigma$ to be the reference state and call $\rho$ the target state. The Umegaki relative entropy \citep{Umegaki1962} is defined as
\begin{equation}
\D(\rho\|\sigma)\coloneqq\Tr[\rho(\ln\rho-\ln\sigma)].
\label{eq:relative-entropy}
\end{equation}
The logarithms are natural and act on the respective supports. If the support inclusion fails, the relative entropy is $+\infty$.

We define the loss of relative entropy as
\begin{equation}
\delta_{\sigma,\N}(\rho)\coloneqq
\D(\rho\|\sigma)-\D(\N(\rho)\|\N(\sigma)).
\label{eq:intro-loss}
\end{equation}
Let $\nu\coloneqq\N(\sigma)$ be the output reference state, and let $\N^\dagger$ be the Hilbert--Schmidt adjoint of $\N$. For each operator $X$ supported on $\supp\nu$, the ordinary Petz recovery channel $\R_{\sigma,\N}\colon B\to A$ \citep{Petz1986,Petz1988} is defined as
\begin{equation}
\R_{\sigma,\N}(X)
\coloneqq \sigma^{1/2}\N^\dagger\!\left(\nu^{-1/2}X\nu^{-1/2}\right)\sigma^{1/2}.
\label{eq:intro-petz}
\end{equation}
The inverse is taken on $\supp\nu$. We specify the action outside this support in Section~\ref{sec:preliminaries}. We use \emph{ordinary} to distinguish \eqref{eq:intro-petz} from the rotated Petz channels discussed in Section~\ref{sec:rotated}.

The Petz channel in \eqref{eq:intro-petz} always recovers $\sigma$ from $\nu$. We denote its reconstruction of $\rho$ by
\begin{equation}
\tau\coloneqq(\R_{\sigma,\N}\circ\N)(\rho).
\label{eq:intro-k-tau}
\end{equation}
To quantify the accuracy of recovery, we use the fidelity \citep{Uhlmann1976} and the normalized trace distance, given respectively by
\begin{equation}
F(\rho,\tau)\coloneqq\trnorm{\sqrt\rho\sqrt\tau}^{\,2}
\qquad\text{and}\qquad
\frac12\trnorm{\rho-\tau}.
\label{eq:distances}
\end{equation}
A fidelity near one signifies accurate recovery. We call $1-F(\rho,\tau)$ the infidelity. A normalized trace distance near one means that a measurement can distinguish the original state from the recovered state almost perfectly.

Following the work of Fawzi and Renner on approximate quantum Markov chains \citep{FawziRenner2015}, several recovery theorems established that a small loss of relative entropy guarantees high fidelity for a suitable choice of recovery channel \citep{Wilde2015,SutterTomamichelHarrow2016,JungeEtAl2018,SutterBertaTomamichel2017}. For example, one can average rotated Petz channels with a probability density that is independent of the states and the noise. Can we dispense with the average and use the ordinary Petz channel in \eqref{eq:intro-petz}?

One proposal for quantifying the accuracy of ordinary Petz recovery was the inequality
\begin{equation}
\delta_{\sigma,\N}(\rho)\overset{?}{\ge}-\ln F(\rho,\tau),
\label{eq:proposed}
\end{equation}
which would follow from a conjectured monotonicity in the R\'enyi parameter \citep[Consequence~27, Eq.~(6.24)]{SeshadreesanBertaWilde2015}. Bhattacharya gave a qubit counterexample to \eqref{eq:proposed} \citep[Example~1]{Bhattacharya2026}. One could still ask whether a weaker lower bound holds. For example, Berta, Lemm, and Wilde considered the squared Bures distance $2(1-\sqrt{F(\rho,\tau)})$ and established equivalences among several proposed recovery inequalities \citep[Theorem~5]{BertaLemmWilde2015}. Could even a small positive multiple of the squared Bures distance serve as a lower bound on the loss in \eqref{eq:intro-loss}?

To understand what such a bound would require, consider the role of the spectra of the states. Earlier estimates for ordinary Petz recovery involve inverse powers of small eigenvalues \citep{CarlenVershynina2020,GaoWilde2021}. Yang obtained a bound that can instead be expressed in terms of how many distinct eigenvalues occur \citep[Theorem~IV.5]{Yang2026}. Is the dependence on the number of eigenvalues a consequence of the proof, or is it necessary for recovery? We show that the largest coefficient of the squared Bures distance is asymptotic to the reciprocal of the sum of the two eigenvalue counts defined below.

\subsection{Summary of results}
For a positive semidefinite operator $X$, let $n_X$ denote the number of distinct positive eigenvalues of $X$. The bound involves two such counts, one for the target state $\rho$ and one for the output reference state $\N(\sigma)$. Their sum is
\begin{equation}
k\coloneqq n_\rho+n_{\N(\sigma)}.
\label{eq:intro-count-k}
\end{equation}
For the state $\tau$ in \eqref{eq:intro-k-tau}, Theorem~\ref{thm:count} gives
\begin{equation}
\delta_{\sigma,\N}(\rho)
\ge \frac{2(1-\sqrt{F(\rho,\tau)})}{k}
\ge \frac{1-F(\rho,\tau)}{k}
\ge \frac{1}{k}\left(\tfrac12\trnorm{\rho-\tau}\right)^2.
\label{eq:intro-count}
\end{equation}
For strictly positive states, the eigenvalue-count part of Yang's pointwise recovery estimate \citep[Theorem~IV.5]{Yang2026} gives the first inequality in \eqref{eq:intro-count} with $1/k$ in place of $2/k$. We obtain the factor of two by proving a sharper estimate for a sum of exponentials at zero. We also treat states with zero eigenvalues, an extension anticipated in \citet[Section~V.C]{Yang2026}. This distinction matters even for a pure input state. Its single positive eigenvalue contributes one to $k$, regardless of the dimension.

How large can the coefficient of $1-F(\rho,\tau)$ be if it depends only on $k$? For every $k\ge4$, we show that the best such coefficient lies between $1/k$ and $1/(k-2)$. Thus \eqref{eq:intro-count} gives the optimal leading constant. The same is true for the other two recovery errors in \eqref{eq:intro-count}. The examples establishing these statements use the measurement described at the beginning of the paper. They address the dependence on $k$, a different question from the optimal exponent of the loss in a trace distance bound studied in \citet[Proposition~IV.9]{Yang2026}.

A second choice of the states gives an even larger discrepancy. For every integer $n\ge4$, Theorem~\ref{thm:faithful-counterexample} gives strictly positive states $\widetilde\rho_n$ and $\sigma_n$ on $\C^{n+1}$ and a channel $\N_n$ with two Kraus operators. For the recovered state $\widetilde\tau_n\coloneqq(\R_{\sigma_n,\N_n}\circ\N_n)(\widetilde\rho_n)$, we obtain
\begin{equation}
0\le\delta_{\sigma_n,\N_n}(\widetilde\rho_n)\le\frac{3\ln n}{n},\qquad
F(\widetilde\rho_n,\widetilde\tau_n)\le\frac3n,\qquad
\frac12\trnorm{\widetilde\rho_n-\widetilde\tau_n}\ge\sqrt{1-\frac3n}.
\label{eq:intro-counterexample}
\end{equation}
Thus a vanishing loss of relative entropy is compatible with a recovery fidelity tending to zero. Corollary~\ref{cor:no-modulus} rules out every dimension-independent upper bound on the normalized trace distance that tends to zero with the loss.

In a related recovery problem, we are given systems $X$ and $B$ and would like to reconstruct a missing system $E$ by acting on $B$ alone. The ordinary Petz channel is then specified by the marginal state on $EB$. Corollary~\ref{cor:cmi} shows that the reconstruction can have arbitrarily low fidelity even when the conditional mutual information $I(E;X|B)$ is arbitrarily small. Both the missing system $E$ and the untouched system $X$ can be classical registers. We obtain this consequence by combining Theorem~\ref{thm:faithful-counterexample} with the classical flagging argument of \citet[Theorem~5]{BertaLemmWilde2015} and taking tensor powers. Table~\ref{tab:results} summarizes the results.

\begin{table}[!t]
\centering\small
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{0.29\linewidth}>{\raggedright\arraybackslash}X l@{}}
\toprule
Setting & Guarantee or counterexample & Result \\
\midrule
Bounded eigenvalue count $k$ & $\delta_{\sigma,\N}(\rho)\ge(1-F(\rho,\tau))/k$ & Theorem~\ref{thm:count}\\
Growing eigenvalue count $k$ & Best $c$ in $\delta\ge c(1-F)$ satisfies $c\sim 1/k$ & Corollary~\ref{cor:order}\\
Full-rank input states & Loss and fidelity both tend to zero & Theorem~\ref{thm:faithful-counterexample}\\
Recovery of a missing system & $I(E;X|B)$ and recovery fidelity both tend to zero & Corollary~\ref{cor:cmi}\\
\bottomrule
\end{tabularx}
\caption{Accuracy of ordinary Petz recovery. The count $k$ in \eqref{eq:intro-count-k} includes distinct positive eigenvalues only. The first row sharpens the fidelity consequence of Yang's estimate \citep{Yang2026}. In the last two rows, a measurement distinguishes the original and recovered states with probability tending to one for equal prior probabilities.}
\label{tab:results}
\end{table}

\subsection{Paper organization}
Section~\ref{sec:preliminaries} explains how to treat states with zero eigenvalues. Section~\ref{sec:count} proves the recovery bound in \eqref{eq:intro-count}. Readers interested first in the counterexample can proceed directly from Section~\ref{sec:preliminaries} to Section~\ref{sec:construction}, where we construct the states and analyze the measurement. Section~\ref{sec:consequences} gives the two choices of parameters leading to Corollary~\ref{cor:order} and Theorem~\ref{thm:faithful-counterexample}. Sections~\ref{sec:population} and~\ref{sec:implementation} describe the preparation, recovery, and readout procedures. We then examine the range of populations needed for the example, compare classical and quantum recovery, and discuss averaging rotated Petz channels. Section~\ref{sec:cmi} treats the recovery of a missing subsystem. Appendix~\ref{app:numerics} describes the numerical checks.

\section{States with zero eigenvalues}\label{sec:preliminaries}
The target state in our first example is pure, so all but one of its eigenvalues are zero. The Petz formula \eqref{eq:intro-petz} involves an inverse, and the proof of Theorem~\ref{thm:count} will involve imaginary powers of states. We explain how to interpret these operations and why restricting the reference states to their supports preserves both the recovery problem and the count in \eqref{eq:intro-count-k}.

All Hilbert spaces in this paper are finite dimensional. A state is a positive semidefinite operator of trace one. We call a state \emph{faithful} if it is strictly positive on its Hilbert space. A projector is a self-adjoint idempotent. We write $\norm{\ket\psi}$ for the norm of a vector, $\norm{X}$ for the operator norm, $\trnorm{X}\coloneqq\Tr[\sqrt{X^\dagger X}]$ for the trace norm, and $\hsnorm{X}\coloneqq\sqrt{\Tr[X^\dagger X]}$ for the Hilbert--Schmidt norm. We also use $x_+\coloneqq\max\{x,0\}$ for $x\in\RR$.

The fidelity and normalized trace distance in \eqref{eq:distances} are related by the Fuchs--van de Graaf inequalities \citep{FuchsVanDeGraaf1999}
\begin{equation}
1-\sqrt{F(\rho,\tau)}\le\tfrac12\trnorm{\rho-\tau}\le\sqrt{1-F(\rho,\tau)}.
\label{eq:fvdg}
\end{equation}
The last expression is the sine distance between the normalized states $\rho$ and $\tau$ \citep{Rastegin2006}. For two pure states, the upper bound holds with equality. Indeed, the difference of their density operators has trace zero, rank at most two, and squared Hilbert--Schmidt norm $2(1-F(\rho,\tau))$. Its two possible nonzero eigenvalues are thus $\pm\sqrt{1-F(\rho,\tau)}$.

Let $X$ be a positive semidefinite operator. For every eigenvalue $\lambda$ of $X$, let $P_\lambda^X$ be the corresponding spectral projector. We define complex powers of $X$ for $z\in\C$ and the number $n_X$ in \eqref{eq:intro-count-k} by
\begin{equation}
X^z\coloneqq\sum_{\lambda>0} e^{z\ln\lambda}P_\lambda^X,\qquad
n_X\coloneqq\bigl|\{\lambda\in\spec X:\lambda>0\}\bigr|.
\label{eq:support-powers}
\end{equation}
In particular, $P_X\coloneqq X^0$ is the projector onto $\supp X$. The sum in \eqref{eq:support-powers} is analytic in $z$. Each positive eigenvalue $\lambda$ contributes one oscillation $e^{is\ln\lambda}$ to $X^{is}$ as $s$ varies over $\RR$. A zero eigenvalue contributes none.

A quantum channel $\N\colon A\to B$ is a completely positive, trace-preserving linear transformation. In terms of Kraus operators $K_j\colon A\to B$, the channel and its Hilbert--Schmidt adjoint are given by
\begin{equation}
\N(X)=\sum_j K_jXK_j^\dagger,\qquad
\N^\dagger(Y)=\sum_j K_j^\dagger YK_j,\qquad
\sum_jK_j^\dagger K_j=I_A.
\label{eq:kraus}
\end{equation}
Here $X$ and $Y$ act on $A$ and $B$, respectively. Denote the two output states by
\begin{equation}
\eta\coloneqq\N(\rho),\qquad \nu\coloneqq\N(\sigma).
\label{eq:outputs}
\end{equation}
For each $j$, the range of $K_j\sqrt\rho$ lies in $\supp\eta$. To see this, take a vector $\ket v$ in the kernel of $\eta$. Then
\begin{equation}
0=\bra v\eta\ket v=\sum_j\norm{\sqrt\rho K_j^\dagger\ket v}^{\,2},
\label{eq:kernel-sum}
\end{equation}
so every term vanishes. Thus $P_\eta K_j\sqrt\rho=K_j\sqrt\rho$. Multiplying on the left by $K_j^\dagger$ and summing over $j$ gives $\N^\dagger(P_\eta)\sqrt\rho=\sqrt\rho$. Since $\sqrt\rho$ has range $\supp\rho$, we obtain
\begin{equation}
P_\eta K_j\sqrt\rho=K_j\sqrt\rho,\qquad
\N^\dagger(P_\eta)P_\rho=P_\rho.
\label{eq:kraus-support}
\end{equation}

Applying the same argument to $\sigma$ and $\nu$ shows that every $K_j$ maps $\supp\sigma$ into $\supp\nu$. Since $\supp\rho\subseteq\supp\sigma$, it follows that $\supp\eta\subseteq\supp\nu$. In particular, we only need the action of $\R_{\sigma,\N}$ on $\supp\nu$ to recover either input state. The formula \eqref{eq:intro-petz} indeed preserves the trace there, because
\begin{equation}
\Tr[\R_{\sigma,\N}(Y)]
=\Tr[\nu^{-1/2}Y\nu^{-1/2}\N(\sigma)]
=\Tr[P_\nu Y].
\label{eq:trace-petz}
\end{equation}
Also, $P_\nu K_j\sqrt\sigma=K_j\sqrt\sigma$ and \eqref{eq:kraus} give $\R_{\sigma,\N}(\nu)=\sqrt\sigma\,\N^\dagger(P_\nu)\sqrt\sigma=\sigma$. To obtain a channel on all of $B$, fix a state $\omega_A$ and define
\begin{equation}
\widehat\R(Y)\coloneqq\R_{\sigma,\N}(P_\nu YP_\nu)
+\Tr[(I_B-P_\nu)Y]\,\omega_A.
\label{eq:petz-completion}
\end{equation}
Both terms are completely positive, and their traces add to $\Tr[Y]$ by \eqref{eq:trace-petz}.

For the analysis, we can equivalently restrict the systems $A$ and $B$ to $\supp\sigma$ and $\supp\nu$, respectively. The restricted Kraus operators $P_\nu K_jP_\sigma$ satisfy the completeness relation on $\supp\sigma$ because $P_\nu K_jP_\sigma=K_jP_\sigma$. In \eqref{eq:intro-petz}, the outside factors $\sqrt\sigma$ and the supported inverses $\nu^{-1/2}$ already implement these restrictions. Hence neither the reconstructed state in \eqref{eq:intro-k-tau} nor the loss in \eqref{eq:intro-loss} changes. No positive eigenvalue is removed. In Section~\ref{sec:count}, we can therefore take $\sigma$ and $\nu$ to be faithful while allowing $\rho$ and $\eta$ to have kernels.

\section{Recovery controlled by the number of eigenvalues}\label{sec:count}
Suppose that the dimensions of the input and output systems increase, but the number of distinct positive eigenvalues of each of the states $\rho$ and $\N(\sigma)$ stays bounded. How well does the ordinary Petz channel recover $\rho$ in this case? We show that a small loss of relative entropy guarantees high fidelity, regardless of the multiplicities of the eigenvalues or how close they are to zero.

\begin{theorem}[Fidelity of Petz recovery]\label{thm:count}
Let $\rho$ and $\sigma$ be states on a finite-dimensional system $A$ satisfying $\supp\rho\subseteq\supp\sigma$, and let $\N\colon A\to B$ be a quantum channel with finite-dimensional output system $B$. Let $\tau\coloneqq(\R_{\sigma,\N}\circ\N)(\rho)$ be the recovered state and let $k\coloneqq n_\rho+n_{\N(\sigma)}$, where $n_X$ counts the distinct positive eigenvalues of $X$ as in \eqref{eq:support-powers}. The loss of relative entropy in \eqref{eq:intro-loss} satisfies
\begin{equation}
\delta_{\sigma,\N}(\rho)
\ge\frac{2(1-\sqrt{F(\rho,\tau)})}{k}
\ge\frac{1-F(\rho,\tau)}{k}
\ge\frac{1}{k}\left(\tfrac12\trnorm{\rho-\tau}\right)^2 .
\label{eq:count-theorem}
\end{equation}
In particular, for $d_A\coloneqq\dim A$ and $d_B\coloneqq\dim B$, we can replace the last denominator $k$ by $d_A+d_B$.
\end{theorem}

We follow the approach of \citet[Theorem~IV.5]{Yang2026}. The improvement in the coefficient comes from Lemma~\ref{lem:evaluation}. To see it, we express the average of a squared absolute value as the squared Hilbert--Schmidt norm of a matrix. Its rank is bounded by the number of frequencies.

One might try to extend the inequality by giving every zero eigenvalue of $\rho$ a small positive value. For a pure state on a system of dimension at least two, mixing in a small amount of the maximally mixed state would already increase $n_\rho$ from one to two. We instead apply Yang's argument directly on the supports in Section~\ref{sec:preliminaries}.

We begin with two purifications, one of the input state $\rho$ and the other of the recovered state $\tau$ in \eqref{eq:intro-k-tau}. By Uhlmann's theorem, it suffices to show that these purifications are close. We introduce phases into the expressions for the two state vectors and bound their average squared distance by the loss of relative entropy. To bound this distance when the phases are zero, we count how many distinct frequencies occur in each matrix element.

\subsection{Comparing purifications of the input and recovered states}
The Kraus representation \eqref{eq:kraus} of $\N$ gives us a convenient way of purifying both states on the same systems. We first explain the choice of purifications at zero phase and then relate their distance to fidelity.

Recall the output states $\eta=\N(\rho)$ and $\nu=\N(\sigma)$ from \eqref{eq:outputs}. As in Section~\ref{sec:preliminaries}, we restrict $A$ and $B$ to the supports of $\sigma$ and $\nu$, respectively. For each Kraus operator $K_j$, define
\begin{equation}
X_j(0)\coloneqq K_j\sqrt{\rho},
\qquad
Y_j(0)\coloneqq\sqrt{\eta}\,\nu^{-1/2}K_j\sqrt{\sigma}.
\label{eq:zero-amplitudes}
\end{equation}
The reason for this choice is that
\begin{align}
\sum_j X_j(0)^\dagger X_j(0)
&=\sqrt{\rho}\left(\sum_j K_j^\dagger K_j\right)\sqrt{\rho}=\rho,
\label{eq:input-factorization}\\
\sum_j Y_j(0)^\dagger Y_j(0)
&=\sqrt{\sigma}\,\N^\dagger(\nu^{-1/2}\eta\nu^{-1/2})\sqrt{\sigma}=\tau.
\label{eq:recovered-factorization}
\end{align}
Equation~\eqref{eq:input-factorization} follows from trace preservation, and \eqref{eq:recovered-factorization} follows from the Petz formula \eqref{eq:intro-petz}.

To turn the two factorizations into purifications, introduce a register $J$ with an orthonormal basis $\{\ket{b,j}\}_{b,j}$, where $b$ indexes an orthonormal basis of $B$ and $j$ indexes the Kraus operators. For any family $Z=(Z_j)_j$ of operators from $A$ to $B$, set
\begin{equation}
\ket{z}_{AJ}\coloneqq\sum_{b,j} Z_j^\dagger\ket b_B\otimes\ket{b,j}_J .
\label{eq:input-purification}
\end{equation}
Tracing out $J$ leaves only terms with matching indices, so
\begin{equation}
\Tr_J[\ketbra zz]=\sum_{b,j}Z_j^\dagger\ketbra bb Z_j=\sum_j Z_j^\dagger Z_j .
\label{eq:input-marginal}
\end{equation}
Applying \eqref{eq:input-purification} to the two families in \eqref{eq:zero-amplitudes} gives purifications $\ket x$ of $\rho$ and $\ket y$ of $\tau$ by \eqref{eq:input-factorization}--\eqref{eq:recovered-factorization}. The same orthogonality gives their overlap,
\begin{equation}
\langle x|y\rangle
=\sum_j\Tr[X_j(0)Y_j(0)^\dagger]
=\sum_j\Tr[Y_j(0)^\dagger X_j(0)] .
\label{eq:purification-overlap}
\end{equation}
By Uhlmann's theorem \citep{Uhlmann1976}, the absolute value of the overlap of these particular purifications is at most the square root of the fidelity in \eqref{eq:distances}. It follows that
\begin{align}
\sum_j\hsnorm{X_j(0)-Y_j(0)}^2
&=\norm{\ket{x}-\ket{y}}^2=2-2\Rea\langle x|y\rangle
\label{eq:purification-distance}\\
&\ge 2\left(1-\sqrt{F(\rho,\tau)}\right).
\label{eq:fidelity-overlap}
\end{align}
We next relate the sum of squared Hilbert--Schmidt norms in \eqref{eq:purification-distance} to the loss of relative entropy.

\subsection{A bound on the average squared distance}
How do the logarithms in the relative entropy enter a comparison of square roots such as \eqref{eq:zero-amplitudes}? For an eigenvalue $\lambda>0$, the derivative of $\lambda^z$ at $z=0$ is $\ln\lambda$, whereas $\lambda^{1/2+is}=\sqrt{\lambda}\,e^{is\ln\lambda}$ for $s\in\RR$. We use these two facts to express the entropy loss and the overlap in \eqref{eq:purification-overlap} in terms of the same function of a complex variable.

For $s\in\RR$, define the following operators by inserting phases into \eqref{eq:zero-amplitudes}.
\begin{equation}
X_j(s)\coloneqq\eta^{is}K_j\rho^{1/2-is},
\qquad
Y_j(s)\coloneqq\eta^{1/2}\nu^{-1/2+is}K_j\sigma^{1/2-is}.
\label{eq:phase-amplitudes}
\end{equation}
At $s=0$, the identity $P_\eta K_j\sqrt{\rho}=K_j\sqrt{\rho}$ in \eqref{eq:kraus-support} ensures agreement with \eqref{eq:zero-amplitudes} even when $\eta$ has a kernel. Define the difference and the resulting squared distance by
\begin{equation}
E_j(s)\coloneqq X_j(s)-Y_j(s),
\qquad
E(s)\coloneqq\sum_j\hsnorm{E_j(s)}^2 .
\label{eq:error-family}
\end{equation}
What do the two families purify when $s\ne0$? Substituting \eqref{eq:phase-amplitudes} into \eqref{eq:input-marginal} gives
\begin{align}
\sum_j X_j(s)^\dagger X_j(s)&=\rho^{1/2+is}\N^\dagger(P_\eta)\rho^{1/2-is}=\rho,
\label{eq:first-family-norm}\\
\sum_j Y_j(s)^\dagger Y_j(s)&=\sigma^{1/2+is}\N^\dagger\!\left(\nu^{-1/2-is}\eta\nu^{-1/2+is}\right)\sigma^{1/2-is}.
\label{eq:second-family-norm}
\end{align}
The last equality in \eqref{eq:first-family-norm} follows from \eqref{eq:kraus-support}. The second marginal is the output of the rotated Petz channel in \eqref{eq:rotated-petz} acting on $\eta$. It has trace one because $\N(\sigma)=\nu$. Thus both purifications remain normalized. At $s=0$, the second marginal is precisely the state recovered by the ordinary Petz channel.

The next lemma bounds the average of $E(s)$. Readers who wish to see how the eigenvalue count enters the proof can proceed directly to Section~\ref{sec:at-zero} after its statement.

\begin{lemma}[Average squared distance]\label{lem:integrated}
Under the assumptions of Theorem~\ref{thm:count}, the squared distance $E(s)$ in \eqref{eq:error-family} satisfies
\begin{equation}
\delta_{\sigma,\N}(\rho)\ge\int_{\RR} w(s)E(s)\,\dd s,
\qquad
w(s)\coloneqq\frac{\pi}{\cosh(2\pi s)+1}.
\label{eq:integrated-error}
\end{equation}
The function $w$ is a probability density on $\RR$.
\end{lemma}

\begin{proof}
Following \citet[Sections~II--III]{Yang2026}, consider the function
\begin{equation}
g(z)\coloneqq
\Tr\!\left[\rho^{1-z}\sigma^z\N^\dagger(\nu^{-z}\eta^z)\right],
\qquad 0\le\Rea z\le\tfrac12 .
\label{eq:analytic-overlap}
\end{equation}
By \eqref{eq:support-powers}, $g$ is a finite sum of exponentials and is analytic and bounded on this strip. We evaluate $g$ on the two boundary lines.

On the line $\Rea z=0$, we have $g(0)=\Tr[\rho\,\N^\dagger(P_\eta)]=1$ by \eqref{eq:kraus-support}. Since $\trnorm{\rho^{1-is}}=1$ and $\sigma^{is}$ is unitary, trace-norm duality gives
\begin{equation}
|g(is)|\le \norm{\N^\dagger(\nu^{-is}\eta^{is})}\le 1 .
\label{eq:left-boundary}
\end{equation}
The second inequality holds because the unital completely positive adjoint $\N^\dagger$ takes contractions to contractions. Differentiating \eqref{eq:analytic-overlap} at zero gives
\begin{align}
g'(0)
&=\Tr[\rho(\ln\sigma-\ln\rho)\N^\dagger(P_\eta)]
  +\Tr[\eta(\ln\eta-(\ln\nu)P_\eta)]
\label{eq:derivative-support}\\
&=\Tr[\rho(\ln\sigma-\ln\rho)]+\Tr[\eta(\ln\eta-\ln\nu)]
\label{eq:derivative-entropies}\\
&=-\delta_{\sigma,\N}(\rho).
\label{eq:overlap-derivative}
\end{align}
Here logarithms act on the corresponding supports and are set to zero on the kernels. In \eqref{eq:derivative-support}, the first trace comes from differentiating the two input factors and the second from differentiating the two output factors. We used cyclicity of the trace, $\N^\dagger(P_\eta)\rho=\rho$, and $P_\eta\eta=\eta$ to obtain \eqref{eq:derivative-entropies}.

On the line $\Rea z=1/2$, the overlap of the operators in \eqref{eq:phase-amplitudes} is
\begin{align}
\sum_j\Tr[Y_j(s)^\dagger X_j(s)]
&=\Tr\!\left[\sigma^{1/2+is}\N^\dagger(\nu^{-1/2-is}\eta^{1/2+is})\rho^{1/2-is}\right]
\label{eq:overlap-kraus}\\
&=g(\tfrac12+is).
\label{eq:right-overlap}
\end{align}
The first equality uses the Kraus representation of $\N^\dagger$ and the second uses cyclicity. At $s=0$, we recover $g(1/2)=\langle x|y\rangle$ from \eqref{eq:purification-overlap}. For every real $s$, Cauchy--Schwarz and \eqref{eq:first-family-norm}--\eqref{eq:second-family-norm} give $|g(1/2+is)|\le1$. Expanding the squared norms in \eqref{eq:error-family} now gives
\begin{equation}
E(s)=2-2\Rea g(\tfrac12+is).
\label{eq:error-overlap}
\end{equation}

We now relate the two boundary calculations. The function $h(z)\coloneqq1-\Rea g(z)$ is bounded and harmonic in the strip, continuous on its closure, and nonnegative on both boundary lines. The Poisson formula for a strip expresses $h(x)$ at an interior point $0<x<1/2$ as a weighted average of its boundary values \citep{Widder1961,Yang2026},
\begin{align}
h(x)&=\int_{\RR}K_-(x,s)h(is)\,\dd s
+\int_{\RR}K_+(x,s)h(\tfrac12+is)\,\dd s,\label{eq:strip-poisson}\\
K_\pm(x,s)&\coloneqq\frac{\sin(2\pi x)}{\cosh(2\pi s)\pm\cos(2\pi x)} .
\label{eq:strip-kernels}
\end{align}
One can check the signs and normalization of the kernels by mapping the strip onto the upper half-plane via $z\mapsto e^{2\pi i z}$. The left and right boundary points with imaginary part $s$ map to $u=e^{-2\pi s}$ and $u=-e^{-2\pi s}$, respectively. Substituting these values into the half-plane Poisson density
\begin{equation}
\frac{\sin(2\pi x)}{\pi |u-e^{2\pi i x}|^2}
\label{eq:poisson-half-plane}
\end{equation}
and multiplying by $|\dd u/\dd s|=2\pi e^{-2\pi s}$ gives \eqref{eq:strip-kernels}.

We only need the contribution from the right boundary. Drop the nonnegative first integral in \eqref{eq:strip-poisson} and use $\cos(2\pi x)\le1$ in the denominator of $K_+$. Since $2h(1/2+is)=E(s)$ by \eqref{eq:error-overlap}, we obtain
\begin{equation}
\frac{h(x)}{x}\ge
\frac{\sin(2\pi x)}{2\pi x}\int_{\RR} w(s) E(s)\,\dd s .
\label{eq:poisson-bound}
\end{equation}
Now let $x$ decrease to zero. Since $h(0)=0$, the left side tends to $-\Rea g'(0)=\delta_{\sigma,\N}(\rho)$ by \eqref{eq:overlap-derivative}. The factor in front of the integral tends to one, proving \eqref{eq:integrated-error}. Finally, $w(s)=\frac12\frac{\dd}{\dd s}\tanh(\pi s)$ is nonnegative and integrates to one.
\end{proof}

\subsection{From an average to the value at zero}\label{sec:at-zero}
Lemma~\ref{lem:integrated} bounds the average of $E(s)$, whereas \eqref{eq:purification-distance} concerns $E(0)$. A continuous function can be large at zero and have a small average if it is appreciable only in a sufficiently short interval about zero. For a sum of $m$ oscillating exponentials, \citet[Lemma~IV.2, at parameter zero]{Yang2026} bounds the squared absolute value at zero by $2m$ times its average against $w$. The exact form of $w$ allows us to replace $2m$ by $m$.

\begin{lemma}[Evaluation at zero]\label{lem:evaluation}
Let $m$ be a positive integer, let $\omega_1,\ldots,\omega_m$ be distinct real numbers, and let $c_1,\ldots,c_m$ be complex numbers. Define
\begin{equation}
p(s)\coloneqq\sum_{\ell=1}^m c_\ell e^{i\omega_\ell s},\qquad s\in\RR .
\label{eq:finite-frequency}
\end{equation}
For the probability density $w$ in \eqref{eq:integrated-error}, we have
\begin{equation}
|p(0)|^2\le m\int_{\RR}w(s)|p(s)|^2\,\dd s .
\label{eq:frequency-evaluation}
\end{equation}
\end{lemma}
\begin{proof}
The useful property of $w$ is that it is the probability density of a difference of two independent, identically distributed random variables. To see this, let $X$ and $Y$ be independent exponential random variables of mean one and set $S\coloneqq(\ln X-\ln Y)/(2\pi)$. Conditioning on $Y$ gives
\begin{equation}
\Pr\{S\le s\}=\int_0^\infty (1-e^{-y e^{2\pi s}})e^{-y}\,\dd y
=\frac{e^{2\pi s}}{1+e^{2\pi s}} .
\label{eq:log-ratio}
\end{equation}
Differentiating gives $2\pi e^{2\pi s}/(1+e^{2\pi s})^2=w(s)$.

We seek an operator whose trace is $p(0)$ and whose squared Hilbert--Schmidt norm is the average in \eqref{eq:frequency-evaluation}. For $1\le j\le m$, let $v_j(x)\coloneqq x^{i\omega_j/(2\pi)}$ for $x>0$. Equip the span of these functions with the inner product
\begin{equation}
\langle v_j|v_\ell\rangle
\coloneqq \mathbb E\!\left[\overline{v_j(X)}v_\ell(X)\right].
\label{eq:frequency-inner-product}
\end{equation}
The factorization $e^{i\omega_j S}=v_j(X)\overline{v_j(Y)}$ suggests using the rank-one operators $\ketbra{v_j}{v_j}$. Each $v_j$ has norm one, so the operator $T\coloneqq\sum_j c_j\ketbra{v_j}{v_j}$ has trace $\sum_j c_j=p(0)$. Expanding the square and taking the two expectations separately gives
\begin{align}
\int_{\RR}w(s)|p(s)|^2\,\dd s
&=\mathbb E[|p(S)|^2]\label{eq:frequency-mean}\\
&=\sum_{j,\ell}\overline{c_j}c_\ell
 \langle v_j|v_\ell\rangle\langle v_\ell|v_j\rangle\label{eq:frequency-sum}\\
&=\Tr[T^\dagger T].
\label{eq:frequency-norm}
\end{align}
Finally, Cauchy--Schwarz for the Hilbert--Schmidt inner product gives
\begin{equation}
|p(0)|^2=|\Tr[I^\dagger T]|^2
\le \Tr[I]\,\Tr[T^\dagger T]\le m\,\Tr[T^\dagger T],
\label{eq:frequency-trace}
\end{equation}
since the span of the $m$ functions has dimension at most $m$.
\end{proof}

\subsection{How many frequencies occur in a matrix element?}
Each operator in \eqref{eq:phase-amplitudes} contains two factors with phases. If we expand both factors, we have to count pairs of eigenvalues. A choice of basis fixes one of these eigenvalues in each matrix element.

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Choose orthonormal eigenbases $\{\ket b\}_b$ of $\eta$ and $\{\ket a\}_a$ of $\sigma$, as in \citet[Eq.~(IV.20)]{Yang2026}. Fix one row $b$ and one column $a$ with corresponding eigenvalues $\lambda$ and $\mu$. The support reduction in Section~\ref{sec:preliminaries} ensures that $\mu>0$. If $\lambda=0$, the row vanishes in both operators in \eqref{eq:phase-amplitudes}. If $\lambda>0$, the spectral expansion in \eqref{eq:support-powers} gives
\begin{align}
\bra b X_j(s)\ket a
&=\sum_r\sqrt r\,e^{is(\ln\lambda-\ln r)}\bra b K_j P_r^\rho\ket a ,
\label{eq:spectral-input-block}\\
\bra b Y_j(s)\ket a
&=\sum_u\sqrt{\frac{\lambda\mu}{u}}\,e^{is(\ln u-\ln\mu)}\bra b P_u^\nu K_j\ket a .
\label{eq:spectral-block}
\end{align}
Only the distinct positive eigenvalues $r$ of $\rho$ and $u$ of $\nu$ vary in the two sums. The difference $\bra b E_j(s)\ket a$ thus contains at most $n_\rho+n_\nu=k$ frequencies, even if some eigenspaces have large dimension.

The squared Hilbert--Schmidt norm is the sum of the squared absolute values of the matrix elements. Applying Lemma~\ref{lem:evaluation} to each element and then Lemma~\ref{lem:integrated}, we obtain
\begin{align}
E(0)&=\sum_{a,b,j}|\bra b E_j(0)\ket a|^2\label{eq:block-sum-zero}\\
&\le k\int_{\RR}w(s)\sum_{a,b,j}|\bra b E_j(s)\ket a|^2\,\dd s\label{eq:block-evaluation}\\
&=k\int_{\RR} w(s)E(s)\,\dd s\label{eq:block-average}\\
&\le k\delta_{\sigma,\N}(\rho).
\label{eq:count-error}
\end{align}
Combining \eqref{eq:fidelity-overlap} with \eqref{eq:count-error} gives
\begin{equation}
2\left(1-\sqrt{F(\rho,\tau)}\right)\le E(0)\le k\delta_{\sigma,\N}(\rho).
\label{eq:count-final}
\end{equation}
Dividing by $k$ gives the first inequality in \eqref{eq:count-theorem}. The others follow from $1+\sqrt{F(\rho,\tau)}\le2$ and the upper bound in \eqref{eq:fvdg}. Finally, $n_\rho\le d_A$ and $n_\nu\le d_B$ give the dimension bound.
\end{proof}

Theorem~\ref{thm:count} implies that the recovery fidelity is at least $(1-k\delta_{\sigma,\N}(\rho)/2)_+^2$. Thus a bound on $k$ suffices for uniform recovery as the loss tends to zero. For a fixed faithful reference state and a fixed channel, qualitative continuity follows from the compactness argument of \citet[Theorem~5]{Bhattacharya2026}. We next allow the reference state and the channel to vary. Even if $\rho$ is pure, so that $n_\rho=1$, the number $n_{\N(\sigma)}$ of distinct positive eigenvalues of the output reference state can grow.

\section{A channel that leaves the target state unchanged}\label{sec:construction}
Consider a system with $n+1$ levels. We perform an ideal projective measurement of whether the system occupies level zero and then discard the outcome. If the initial state is a superposition of levels $1$ through $n$, then the measurement has no effect on it. Our goal is to choose a reference state for which applying the Petz channel afterward places the system in level zero with probability close to one.

\subsection{Choice of the target and reference states}
The measurement removes coherence between level zero and each of the other levels. We choose a reference state that has precisely these coherences. By choosing the populations of the latter levels to decrease geometrically, we can make the loss of relative entropy small even when the effect of recovery on the target state is large.

Fix an integer $n\ge 2$, and let $\ket 0,\ldots,\ket n$ be an orthonormal basis of $\mathcal H_n\coloneqq\C^{n+1}$. The normalized target state vector and corresponding density operator are defined as
\begin{equation}
\ket{\psi_n}\coloneqq\frac{1}{\sqrt n}\sum_{j=1}^n\ket j,
\qquad
\rho_n\coloneqq\ketbra{\psi_n}{\psi_n}.
\label{eq:family-C-rho}
\end{equation}
To specify the coherences of the reference state, fix $a\in(0,1)$ and set
\begin{equation}
C\coloneqq I+\sqrt a\bigl(\ketbra 0{\psi_n}+\ketbra{\psi_n}0\bigr).
\label{eq:family-C}
\end{equation}
The two normalized vectors $(\ket 0\pm\ket{\psi_n})/\sqrt 2$ are eigenvectors of $C$ with respective eigenvalues $1\pm\sqrt a$. On the orthogonal complement of their span, $C$ acts as the identity. Thus $C$ is strictly positive and has all diagonal entries equal to one.

We can now set the ratio $t\in(0,1)$ of successive populations without losing strict positivity. To do so, scale the $j$th row and column of $C$ by $t^{j/2}$ and then normalize. That is, set
\begin{equation}
D_t\coloneqq\operatorname{diag}(1,t^{1/2},\ldots,t^{n/2}),\quad
A\coloneqq D_tCD_t,\quad
Z_t\coloneqq\sum_{j=0}^nt^j,\quad
\sigma_{n,a,t}\coloneqq\frac{A}{Z_t}.
\label{eq:family-reference}
\end{equation}
Indeed, $D_t$ is invertible and $\Tr[A]=Z_t$. The reference state $\sigma_{n,a,t}$ is faithful, and its only nonzero off-diagonal entries are $\bra 0\sigma_{n,a,t}\ket j=\sqrt{a/n}\,t^{j/2}/Z_t$ and their complex conjugates, for $1\le j\le n$.

Consider the projective measurement with projectors
\begin{equation}
P_0\coloneqq\ketbra 00,\qquad P_L\coloneqq I-P_0.
\label{eq:family-projectors}
\end{equation}
Performing this measurement and forgetting its outcome realizes the pinching channel
\begin{equation}
\N_n\colon\mathcal H_n\to\mathcal H_n,\qquad
\N_n(X)\coloneqq P_0XP_0+P_LXP_L.
\label{eq:pinching}
\end{equation}
Since $P_L\ket{\psi_n}=\ket{\psi_n}$, the channel preserves the target state in \eqref{eq:family-C-rho}. It removes all of the off-diagonal entries of the reference state in \eqref{eq:family-reference}, so that
\begin{equation}
\N_n(\rho_n)=\rho_n,
\qquad
\nu_{n,t}\coloneqq\N_n(\sigma_{n,a,t})=D_t^2/Z_t.
\label{eq:pinching-states}
\end{equation}

How does the ordinary Petz channel act on these output states? For fixed $n,a,t$, write $\sigma\coloneqq\sigma_{n,a,t}$. Observe that $\sigma^{1/2}=A^{1/2}/\sqrt{Z_t}$ and $\nu_{n,t}^{-1/2}=\sqrt{Z_t}D_t^{-1}$. Thus the factors of $\sqrt{Z_t}$ cancel in \eqref{eq:intro-petz}. This suggests defining
\begin{equation}
B\coloneqq A^{1/2}D_t^{-1},
\qquad
\ket\phi\coloneqq B\ket{\psi_n}.
\label{eq:B-phi}
\end{equation}
Using $\N_n^\dagger=\N_n$ in \eqref{eq:intro-petz} and then commuting $D_t^{-1}$ with both projectors in \eqref{eq:family-projectors}, we find that
\begin{align}
\R_{\sigma,\N_n}(X)
&=A^{1/2}\N_n\!\left(D_t^{-1}XD_t^{-1}\right)A^{1/2}\\
&=B\N_n(X)B^\dagger.
\label{eq:petz-family}
\end{align}
Although $B$ need not be unitary, it preserves inner products between vectors in the range of $P_L$. In fact,
\begin{align}
B^\dagger B&=D_t^{-1}AD_t^{-1}=C,\label{eq:B-gram}\\
(BP_0)^\dagger BP_0+(BP_L)^\dagger BP_L
&=P_0CP_0+P_LCP_L=I,
\label{eq:petz-kraus-normalization}
\end{align}
where we used $P_0CP_0=P_0$ and $P_LCP_L=P_L$ from \eqref{eq:family-C}. Thus $BP_0$ and $BP_L$ are Kraus operators of a trace-preserving channel, and $\ket\phi$ is a unit vector. Applying \eqref{eq:petz-family} to the output state $\rho_n$ in \eqref{eq:pinching-states} gives the pure recovered state
\begin{equation}
\tau_{n,a,t}\coloneqq(\R_{\sigma,\N_n}\circ\N_n)(\rho_n)=\ketbra\phi\phi .
\label{eq:pure-recovery}
\end{equation}
By the pure-state formulas for fidelity and normalized trace distance,
\begin{equation}
F_{n,a,t}\coloneqq F(\rho_n,\tau_{n,a,t})=|\langle\psi_n|\phi\rangle|^2,
\qquad
\tfrac14\trnorm{\rho_n-\tau_{n,a,t}}^2=1-F_{n,a,t}.
\label{eq:pure-fidelity}
\end{equation}
The identity $B^\dagger B=C$ in \eqref{eq:B-gram} explains the role of $a$. The vectors $B\ket 0$ and $B\ket{\psi_n}$ have overlap $\sqrt a$ even though $\ket 0$ and $\ket{\psi_n}$ are orthogonal. We will see that $B\ket 0$ stays close to $\ket 0$ for small $t$. Thus, for $a$ close to one, the recovered state has most of its population in level zero.

The fact that $\N_n(\rho_n)=\rho_n$ also simplifies the loss of relative entropy. The two terms involving $\ln\rho_n$ cancel in \eqref{eq:intro-loss}, as do the two terms involving $\ln Z_t$. We thus obtain
\begin{align}
\delta_{n,a,t}
&\coloneqq\delta_{\sigma_{n,a,t},\N_n}(\rho_n)
=\bra{\psi_n}(\ln\nu_{n,t}-\ln\sigma_{n,a,t})\ket{\psi_n}\label{eq:family-loss-definition}\\
&=\bra{\psi_n}(\ln D_t^2-\ln A)\ket{\psi_n}.
\label{eq:family-loss}
\end{align}

For comparison, the output relative entropy itself is
\begin{equation}
\D(\rho_n\|\nu_{n,t})=\ln Z_t+\frac{n+1}{2}\ln\frac1t .
\label{eq:output-entropy}
\end{equation}
Indeed, $\ket{\psi_n}$ gives each $\ln(t^j/Z_t)$ with $1\le j\le n$ weight $1/n$. For fixed $a,t\in(0,1)$, both relative entropies grow linearly with $n$, even though their difference tends to zero as we show next.

\subsection{Bounding the recovery error and the loss of relative entropy}
To show that the Petz channel recovers $\rho_n$ poorly, it suffices to lower bound the probability of observing level zero in $\tau_{n,a,t}$. Estimating the loss in \eqref{eq:family-loss} requires a different calculation. We express the logarithms as integrals of inverses and use the geometric progression of the populations in \eqref{eq:pinching-states} to bound the resulting terms.

\begin{proposition}\label{prop:family-estimates}
For every integer $n\ge2$ and $a,t\in(0,1)$, consider the states $\rho_n$ and $\sigma_{n,a,t}$ and the channel $\N_n$ in \eqref{eq:family-C-rho}--\eqref{eq:pinching}. The recovered state $\tau_{n,a,t}$ in \eqref{eq:pure-recovery} satisfies
\begin{equation}
1-F_{n,a,t}=\tfrac14\trnorm{\rho_n-\tau_{n,a,t}}^2
\ge L(a,t)\coloneqq
\left(\sqrt a-\sqrt{\frac{t}{1-t}}\right)_+^2,
\label{eq:family-error-bound}
\end{equation}
where $x_+\coloneqq\max\{x,0\}$ for $x\in\RR$. The loss of relative entropy in \eqref{eq:family-loss} satisfies
\begin{equation}
0\le\delta_{n,a,t}\le\frac{U(a,t)}n,\qquad
U(a,t)\coloneqq 2\frac{1+3\sqrt t}{1-\sqrt t}\ln\frac{1}{1-a}.
\label{eq:family-loss-bound}
\end{equation}
\end{proposition}

\begin{proof}
We first show that the vector $\ket\phi$ in \eqref{eq:B-phi} has a large component along $\ket 0$ when $a$ is close to one and $t$ is small. We can compute the overlap of $\ket\phi$ with the vector $\ket u\coloneqq B\ket 0$ exactly. Indeed, \eqref{eq:family-C} and \eqref{eq:B-gram} imply that
\begin{equation}
\norm{\ket u}=\norm{\ket\phi}=1,\qquad
\langle u|\phi\rangle=\bra 0C\ket{\psi_n}=\sqrt a .
\label{eq:u-phi-overlap}
\end{equation}
To bound the weight of $\ket u$ outside level zero, recall that $\ket u=A^{1/2}\ket 0$ by \eqref{eq:B-phi}. The scalar inequality $|\sqrt x-1|\le|x-1|$ for $x\ge0$ holds on each eigenspace of $A$. Since $P_L\ket0=0$, we obtain
\begin{align}
\norm{P_L\ket u}^2&\le\norm{(A^{1/2}-I)\ket0}^2\le\norm{(A-I)\ket0}^2\label{eq:u-operator}\\
&=\frac an\sum_{j=1}^n t^j\le\frac{at}{n(1-t)}\le\frac{t}{1-t}.
\label{eq:u-outside-zero}
\end{align}
Here we used the first column of $A$ in \eqref{eq:family-reference}. We keep the intermediate bound in \eqref{eq:u-outside-zero} for use in Section~\ref{sec:range}.
Set $u_0\coloneqq\langle 0|u\rangle$ and $\phi_0\coloneqq\langle 0|\phi\rangle$. Inserting $I=P_0+P_L$ into \eqref{eq:u-phi-overlap} and applying the Cauchy--Schwarz inequality gives
\begin{align}
\sqrt a
&\le |u_0||\phi_0|+\norm{P_L\ket u}\norm{P_L\ket\phi}\\
&\le |\phi_0|+\sqrt{\frac{t}{1-t}},
\label{eq:phi-zero-bound}
\end{align}
where the second inequality follows from \eqref{eq:u-outside-zero} and normalization. Thus the probability $|\phi_0|^2$ of observing level zero is at least $L(a,t)$. Since $\ket{\psi_n}=P_L\ket{\psi_n}$,
\begin{equation}
F_{n,a,t}=|\bra{\psi_n}P_L\ket\phi|^2
\le\norm{P_L\ket\phi}^2=1-|\phi_0|^2.
\label{eq:fidelity-zero-population}
\end{equation}
This proves \eqref{eq:family-error-bound} by the pure-state identity in \eqref{eq:pure-fidelity}.

We next bound the loss of relative entropy. To display the block structure of $A$ in \eqref{eq:family-reference}, set
\begin{equation}
b\coloneqq a/n,\qquad q_j\coloneqq t^j\quad(1\le j\le n).
\label{eq:family-weights}
\end{equation}
With $T\coloneqq\operatorname{diag}(q_1,\ldots,q_n)$ and $\ket v\coloneqq\sum_{j=1}^n\sqrt{q_j}\ket j$ on the range of $P_L$, we have
\begin{equation}
A=\begin{pmatrix}1&\sqrt b\,\bra v\\ \sqrt b\,\ket v&T\end{pmatrix}.
\label{eq:arrowhead}
\end{equation}
For $x>0$, integrating $(1+s)^{-1}-(x+s)^{-1}$ from zero to infinity gives $\ln x$. Applying this identity to the eigenvalues of $D_t^2$ and $A$ separately gives
\begin{equation}
\ln D_t^2-\ln A
=\int_0^\infty\bigl[(A+sI)^{-1}-(D_t^2+sI)^{-1}\bigr]\,\dd s.
\label{eq:resolvent-log}
\end{equation}
In \eqref{eq:family-loss}, only the lower-right block of the integrand contributes, because $\ket{\psi_n}$ belongs to the range of $P_L$. The corresponding block of $(D_t^2+sI)^{-1}$ is $(T+sI)^{-1}$. To compute the other block, consider the Schur complement $S(s)$ of $T+sI$ in $A+sI$, defined for $s\ge0$ by
\begin{equation}
H(s)\coloneqq b\bra v(T+sI)^{-1}\ket v=b\sum_{j=1}^n\frac{q_j}{s+q_j},
\qquad
S(s)\coloneqq 1+s-H(s).
\label{eq:schur-functions}
\end{equation}
Here $H(s)$ decreases from $a$ to zero, so $S(s)\ge1-a>0$. To find the lower-right block of the inverse, solve $(A+sI)(x\ket0+\ket y)=\ket z$ for a scalar $x$ and a vector $\ket y$, with $\ket y$ and $\ket z$ in the range of $P_L$. Writing $G\coloneqq(T+sI)^{-1}$, the second row gives $\ket y=G(\ket z-\sqrt b\,x\ket v)$. The first row then gives $S(s)x=-\sqrt b\,\bra vG\ket z$. Substituting for $x$ in the expression for $\ket y$ gives
\begin{equation}
[(A+sI)^{-1}]_{LL}
=(T+sI)^{-1}
+\frac b{S(s)}(T+sI)^{-1}\ketbra vv(T+sI)^{-1}.
\label{eq:schur-inverse}
\end{equation}
The first term in \eqref{eq:schur-inverse} cancels the lower-right block of $(D_t^2+sI)^{-1}$ in \eqref{eq:resolvent-log}. To evaluate the rank-one term in the state $\rho_n$, observe from \eqref{eq:family-C-rho} that
\begin{equation}
\bra{\psi_n}(T+sI)^{-1}\ket v
=\frac1{\sqrt n}\sum_{j=1}^n\frac{\sqrt{q_j}}{s+q_j}.
\label{eq:family-resolvent-overlap}
\end{equation}
We conclude from \eqref{eq:family-loss} and \eqref{eq:resolvent-log}--\eqref{eq:family-resolvent-overlap} that
\begin{equation}
\delta_{n,a,t}
=\frac bn\int_0^\infty
\frac{\left(\displaystyle\sum_{j=1}^n\frac{\sqrt{q_j}}{s+q_j}\right)^2}
{1+s-H(s)}\,\dd s.
\label{eq:exact-loss-integral}
\end{equation}
All $q_j$ are positive and $S(0)=1-a>0$. The nonnegative integrand is thus bounded near zero, and it decays as $s^{-3}$ at infinity.

It remains to control the square of the sum in \eqref{eq:exact-loss-integral}. For fixed $s\ge0$, write
\begin{equation}
f_j\coloneqq\frac{\sqrt{q_j}}{s+q_j},\qquad
r\coloneqq\sqrt t,\qquad
-H'(s)=b\sum_{j=1}^n f_j^2.
\label{eq:resolvent-terms}
\end{equation}
The derivative on the right follows from \eqref{eq:schur-functions}. We would like to bound $(\sum_j f_j)^2$ by a constant times $\sum_j f_j^2$, with the constant independent of $n$. Cauchy--Schwarz alone would cost a factor of $n$.

The geometric spacing of the $q_j$ gives a better estimate. Separate the indices into the two groups $q_j\ge s$ and $q_j<s$. Within the first group the terms decrease geometrically as we move toward smaller indices, up to a factor of two. In the second group we move toward larger indices. Indeed, for $d\ge1$ and indices in range,
\begin{align}
q_j\ge s:\qquad
\frac{f_{j-d}}{f_j}
&=r^d\frac{s+q_j}{t^d s+q_j}\le 2r^d,\label{eq:tail-left}\\
q_j<s:\qquad
\frac{f_{j+d}}{f_j}
&=r^d\frac{s+q_j}{s+t^dq_j}\le 2r^d .
\label{eq:tail-right}
\end{align}
For either group $G_0$, pair each $j$ with indices farther in the indicated direction. This counts each unordered pair in the group once. Expanding the square and bounding each cross term by \eqref{eq:tail-left} or \eqref{eq:tail-right} gives
\begin{equation}
\left(\sum_{j\in G_0}f_j\right)^2
\le\left(1+4\sum_{d=1}^\infty r^d\right)\sum_{j\in G_0} f_j^2
=\frac{1+3r}{1-r}\sum_{j\in G_0} f_j^2 .
\label{eq:group-squares}
\end{equation}
Applying $(x+y)^2\le2(x^2+y^2)$ to the two group sums and using \eqref{eq:resolvent-terms}, we obtain
\begin{equation}
b\left(\sum_{j=1}^n f_j\right)^2\le 2\frac{1+3r}{1-r}[-H'(s)] .
\label{eq:pointwise-bound}
\end{equation}
We can now integrate. Substituting \eqref{eq:pointwise-bound} into \eqref{eq:exact-loss-integral} and using $1+s-H(s)\ge1-H(s)>0$ gives
\begin{equation}
\delta_{n,a,t}
\le\frac2n\frac{1+3r}{1-r}\int_0^\infty\frac{-H'(s)}{1-H(s)}\,\dd s
=\frac2n\frac{1+3r}{1-r}\ln\frac1{1-a}.
\label{eq:diagonal-bound}
\end{equation}
The integral is the change in $\ln(1-H(s))$ as $H(s)$ decreases from $a$ to zero. This proves \eqref{eq:family-loss-bound}.
\end{proof}

The same coherences enter the two parts of this proof in different ways. In $\bra 0C\ket{\psi_n}$ the $n$ amplitudes $\sqrt{a/n}$ add with the same phase, giving $\sqrt a$ after normalization. Why do these amplitudes have a smaller effect on the relative entropy? For $s>0$, the functions in \eqref{eq:resolvent-terms} satisfy
\begin{equation}
\sqrt{s}\, f_j=\frac{1}{2\cosh((\ln s-\ln q_j)/2)} .
\label{eq:rescaled-profile}
\end{equation}
Each rescaled term peaks at $s=q_j$. On a logarithmic scale, these peaks are equally spaced, a distance $|\ln t|$ apart. This separation is what allowed us to control the sum in \eqref{eq:pointwise-bound} without losing the factor $1/n$.

\section{The necessary dependence on the number of eigenvalues}\label{sec:consequences}
We use the measurement in \eqref{eq:pinching} to answer two questions. How close is the bound in Theorem~\ref{thm:count} to the best possible bound for a given eigenvalue count? How large can the recovery error be when the loss of relative entropy is small?

\subsection{The optimal leading constant}
For a fixed integer $k\ge4$, consider all pairs of states and channels satisfying the assumptions of Theorem~\ref{thm:count} with $n_\rho+n_{\N(\sigma)}=k$. For any of the three errors
\begin{equation}
e_{\rm B}\coloneqq 2(1-\sqrt{F(\rho,\tau)}),\qquad
e_{\rm F}\coloneqq 1-F(\rho,\tau),\qquad
e_{\rm T}\coloneqq\frac14\trnorm{\rho-\tau}^{\,2},
\label{eq:three-errors}
\end{equation}
let $c_k(e)$ denote the largest coefficient for which $\delta_{\sigma,\N}(\rho)\ge c_k(e)e$ holds throughout this class. Equivalently, $c_k(e)$ is the infimum of $\delta_{\sigma,\N}(\rho)/e$ over examples with $e>0$. The factor of two in $e_{\rm B}$ makes it the squared Bures distance.

\begin{corollary}\label{cor:order}
For each error $e$ in \eqref{eq:three-errors} and each integer $k\ge4$, the optimal coefficient satisfies
\begin{equation}
\frac1k\le c_k(e)\le\frac1{k-2}.
\label{eq:optimal-coefficient}
\end{equation}
In particular, $\lim_{k\to\infty}k c_k(e)=1$.
\end{corollary}
\begin{proof}
The lower bound follows from Theorem~\ref{thm:count}. For the upper bound, set $n=k-2$ and use the states and channel in \eqref{eq:family-C-rho}--\eqref{eq:pinching}. The pure target state has one positive eigenvalue, and the output reference state has $n+1$ distinct positive eigenvalues $t^j/Z_t$ for $0\le j\le n$. Their counts sum to $k$ for every $a,t\in(0,1)$.

We first fix $a$ and let $t$ decrease to zero. By \eqref{eq:family-error-bound}, $e_{\rm T}=e_{\rm F}\ge L(a,t)$, and $e_{\rm B}\ge e_{\rm F}$. Since $L(a,t)\to a$, each error is positive for all sufficiently small $t$. To obtain the leading constant, we use the integral \eqref{eq:exact-loss-integral} before the estimates in \eqref{eq:group-squares}--\eqref{eq:pointwise-bound}. With $f_j$ as in \eqref{eq:resolvent-terms} and $1+s-H(s)\ge1-a$, we have
\begin{equation}
\delta_{n,a,t}\le\frac{a}{n^2(1-a)}\int_0^\infty\left(\sum_{j=1}^n f_j\right)^2\,\dd s .
\label{eq:separated-integral}
\end{equation}
Each diagonal term integrates to one, since $\int_0^\infty q_j/(s+q_j)^2\,\dd s=1$. For $j<\ell$, partial fractions give
\begin{equation}
\int_0^\infty f_j f_\ell\,\dd s
=\frac{\sqrt{q_jq_\ell}\ln(q_j/q_\ell)}{q_j-q_\ell}
=\frac{(\ell-j)|\ln t|\,t^{(\ell-j)/2}}{1-t^{\ell-j}}\longrightarrow0 .
\label{eq:cross-integral}
\end{equation}
There are finitely many pairs because $n$ is fixed. Thus the integral in \eqref{eq:separated-integral} tends to $n$. For each of the three errors we obtain
\begin{equation}
c_k(e)\le\limsup_{t\downarrow0}\frac{\delta_{n,a,t}}{e}
\le\frac{1}{n(1-a)}.
\label{eq:coefficient-limit}
\end{equation}
We can now let $a$ decrease to zero, which gives $c_k(e)\le 1/n=1/(k-2)$.
\end{proof}

The two successive limits give the leading constant. To illustrate the dependence on $n$ for fixed parameters, Figure~\ref{fig:bounds}(a) uses the ratio $\delta_{n,a,t}/(1-\sqrt{F_{n,a,t}})$, which is twice the ratio for the squared Bures distance in \eqref{eq:three-errors}. For a fixed pair $a,t$ with $0<t<a/(1+a)$, the error bound $L(a,t)$ is strictly positive. Combining \eqref{eq:count-theorem} and Proposition~\ref{prop:family-estimates} gives
\begin{equation}
\frac2{n+2}
\le\frac{\delta_{n,a,t}}{1-\sqrt{F_{n,a,t}}}
\le\frac{U(a,t)}{n\left(1-\sqrt{1-L(a,t)}\right)} .
\label{eq:order-sandwich}
\end{equation}
In this comparison the fidelity stays bounded away from one as $n$ increases.

\subsection{Faithful states with almost maximal recovery error}
We would like to make the probability of observing level zero in the recovered state approach one. The bound $L(a,t)$ in \eqref{eq:family-error-bound} suggests taking $a$ close to one and $t$ close to zero. As $a$ approaches one, however, the upper bound $U(a,t)$ in \eqref{eq:family-loss-bound} increases for fixed $t$. We will choose the parameters so that $U(a,t)/n$ still tends to zero.

Before making this choice, we address a separate issue. The target state $\rho_n$ in \eqref{eq:family-C-rho} is pure. We can make it faithful by mixing in a small amount of the reference state $\sigma_{n,a,t}$. This choice is convenient because the Petz channel recovers the reference state exactly.

\begin{lemma}[Mixing with the reference state]\label{lem:mixing}
Let $\rho$ and $\sigma$ be states on a finite-dimensional system $A$ with $\supp\rho\subseteq\supp\sigma$, and let $\N\colon A\to B$ be a channel with finite-dimensional output. For $\lambda\in[0,1]$, define $\rho_\lambda\coloneqq(1-\lambda)\rho+\lambda\sigma$. With the same reference state $\sigma$ and Petz channel $\R_{\sigma,\N}$ as in \eqref{eq:intro-petz}, we have
\begin{align}
\delta_{\sigma,\N}(\rho_\lambda)&\le(1-\lambda)\delta_{\sigma,\N}(\rho),\label{eq:mix-loss}\\
\tfrac12\trnorm{\rho_\lambda-(\R_{\sigma,\N}\circ\N)(\rho_\lambda)}
&=(1-\lambda)\tfrac12\trnorm{\rho-(\R_{\sigma,\N}\circ\N)(\rho)}.
\label{eq:mix-distance}
\end{align}
If $\sigma>0$ and $\lambda>0$, then $\rho_\lambda>0$.
\end{lemma}
\begin{proof}
It suffices for \eqref{eq:mix-loss} to establish that the loss of relative entropy is convex in its first state when $\sigma$ and $\N$ are fixed. Consider a finite ensemble $(p_i,\omega_i)_i$ of states with $\supp\omega_i\subseteq\supp\sigma$ and average state $\bar\omega\coloneqq\sum_i p_i\omega_i$. Omit terms of zero probability so that $\supp\omega_i\subseteq\supp\bar\omega$ for every $i$. Expanding the relative entropies in \eqref{eq:relative-entropy} and using linearity of the trace gives
\begin{equation}
\sum_i p_i\D(\omega_i\|\sigma)-\D(\bar\omega\|\sigma)
=\sum_i p_i\D(\omega_i\|\bar\omega).
\label{eq:ensemble-relative-entropy}
\end{equation}
In particular, the terms containing $\ln\sigma$ cancel. Subtracting the corresponding identity for the output ensemble $(p_i,\N(\omega_i))_i$ with reference state $\N(\sigma)$ gives
\begin{equation}
\sum_i p_i\delta_{\sigma,\N}(\omega_i)-\delta_{\sigma,\N}(\bar\omega)
=\sum_i p_i\bigl[\D(\omega_i\|\bar\omega)-\D(\N(\omega_i)\|\N(\bar\omega))\bigr]\ge0,
\label{eq:loss-convexity}
\end{equation}
where the inequality follows by data processing for each pair $\omega_i,\bar\omega$. Taking the two states to be $\rho$ and $\sigma$ with respective probabilities $1-\lambda$ and $\lambda$ gives \eqref{eq:mix-loss} because $\delta_{\sigma,\N}(\sigma)=0$.

To obtain \eqref{eq:mix-distance}, use linearity and $(\R_{\sigma,\N}\circ\N)(\sigma)=\sigma$ to write
\begin{equation}
\rho_\lambda-(\R_{\sigma,\N}\circ\N)(\rho_\lambda)
=(1-\lambda)\bigl[\rho-(\R_{\sigma,\N}\circ\N)(\rho)\bigr].
\label{eq:mix-difference}
\end{equation}
Taking one half of the trace norm of both sides gives the equality. The last assertion follows from $\rho_\lambda\ge\lambda\sigma$.
\end{proof}

We now take $1-a=1/n$, so that the logarithm in \eqref{eq:family-loss-bound} is $\ln n$. Choosing $\sqrt t=1/n^2$ keeps the remaining factor bounded and makes the correction to $\sqrt a$ in \eqref{eq:family-error-bound} small. Finally, taking $\lambda=1/n$ preserves the limiting normalized trace distance by \eqref{eq:mix-distance}.

\begin{theorem}\label{thm:faithful-counterexample}
For every integer $n\ge4$, consider the states $\rho_n$ and $\sigma_{n,a,t}$ on $\mathcal H_n=\C^{n+1}$ in \eqref{eq:family-C-rho} and \eqref{eq:family-reference}. Let $\N_n$ be the channel with the two Kraus operators in \eqref{eq:pinching}. Set
\begin{equation}
a_n\coloneqq1-\frac1n,\qquad t_n\coloneqq n^{-4},\qquad
\sigma_n\coloneqq\sigma_{n,a_n,t_n},\qquad
\widetilde\rho_n\coloneqq\left(1-\frac1n\right)\rho_n+\frac1n\sigma_n.
\label{eq:explicit-sequence}
\end{equation}
The input states $\widetilde\rho_n$ and $\sigma_n$, their output states, and the recovered state $\widetilde\tau_n\coloneqq(\R_{\sigma_n,\N_n}\circ\N_n)(\widetilde\rho_n)$ are all strictly positive. Define the loss and recovery fidelity as
\begin{equation}
\widetilde\delta_n\coloneqq\delta_{\sigma_n,\N_n}(\widetilde\rho_n),\qquad
\widetilde F_n\coloneqq F(\widetilde\rho_n,\widetilde\tau_n).
\label{eq:faithful-quantities}
\end{equation}
Then the following bounds hold for the loss, fidelity, and normalized trace distance.
\begin{equation}
0\le\widetilde\delta_n\le\frac{3\ln n}{n},\qquad
\widetilde F_n\le\frac3n,\qquad
\tfrac12\trnorm{\widetilde\rho_n-\widetilde\tau_n}\ge\sqrt{1-\frac3n}.
\label{eq:faithful-main-bounds}
\end{equation}
\end{theorem}
\begin{proof}
First consider the pure target state $\rho_n$ in \eqref{eq:family-C-rho}. Substituting the values of $a_n$ and $t_n$ from \eqref{eq:explicit-sequence} into \eqref{eq:family-loss-bound} gives
\begin{equation}
\delta_{n,a_n,t_n}\le B_n\coloneqq
2\frac{1+3/n^2}{1-1/n^2}\frac{\ln n}{n}
\le\frac{3\ln n}{n}.
\label{eq:Bn}
\end{equation}
The last inequality follows from $2(n^2+3)\le3(n^2-1)$ for $n\ge4$.

For the pure target state, the expression inside the positive part in \eqref{eq:family-error-bound} is positive because $1-1/n>1/(n^4-1)$. We obtain
\begin{align}
F_{n,a_n,t_n}
&\le1-\left(\sqrt{1-\frac1n}-\frac1{\sqrt{n^4-1}}\right)^2\\
&\le\frac1n+\frac2{\sqrt{n^4-1}}\\
&\le\frac1n+\frac3{n^2}.
\label{eq:explicit-pure-fidelity}
\end{align}
The second inequality follows by expanding the square and using $\sqrt{1-1/n}\le1$. The third follows from $4n^4\le 9(n^4-1)$.

Applying Lemma~\ref{lem:mixing} to the mixture $\widetilde\rho_n$ in \eqref{eq:explicit-sequence} gives $\widetilde\delta_n\le(1-1/n)B_n$. For the normalized trace distance, we combine \eqref{eq:mix-distance} with the equality in \eqref{eq:pure-fidelity} before applying \eqref{eq:explicit-pure-fidelity}. Thus
\begin{align}
\tfrac14\trnorm{\widetilde\rho_n-\widetilde\tau_n}^2
&=\left(1-\frac1n\right)^2\bigl(1-F_{n,a_n,t_n}\bigr)\\
&\ge\left(1-\frac1n\right)^2\left(1-\frac1n-\frac3{n^2}\right)\\
&=1-\frac3n+\frac5{n^3}-\frac3{n^4}
\ge1-\frac3n.
\label{eq:faithful-distance-calculation}
\end{align}
The upper bound on the normalized trace distance in \eqref{eq:fvdg} then implies that
\begin{equation}
\widetilde F_n\le1-\tfrac14\trnorm{\widetilde\rho_n-\widetilde\tau_n}^2\le\frac3n.
\label{eq:faithful-fidelity-calculation}
\end{equation}
Finally, by \eqref{eq:pinching-states}, \eqref{eq:pure-recovery}, and exact recovery of $\sigma_n$, we have
\begin{align}
\N_n(\widetilde\rho_n)
&=\left(1-\frac1n\right)\rho_n+\frac1n\nu_{n,t_n},\label{eq:faithful-output-mixtures}\\
\widetilde\tau_n
&=\left(1-\frac1n\right)\tau_{n,a_n,t_n}+\frac1n\sigma_n .
\label{eq:faithful-recovered}
\end{align}
The states $\sigma_n$ and $\nu_{n,t_n}$ are strictly positive, so each mixture in \eqref{eq:explicit-sequence}, \eqref{eq:faithful-output-mixtures}, and \eqref{eq:faithful-recovered} has a strictly positive summand.
\end{proof}

We began by asking whether a positive constant could replace the reciprocal of the eigenvalue count in Theorem~\ref{thm:count}. Theorem~\ref{thm:faithful-counterexample} rules out even a bound that would allow the recovery error to approach zero arbitrarily slowly as the loss vanishes. In particular, it rules out a uniform fourth-power trace norm bound of the kind discussed in the remark following Theorem~6 of \citet{Bhattacharya2026}, when the constant must be independent of the states, channel, and dimensions.

\begin{corollary}\label{cor:no-modulus}
Let $\tau\coloneqq(\R_{\sigma,\N}\circ\N)(\rho)$ be the ordinary Petz reconstruction. There is no constant $c>0$ such that
\begin{equation}
\delta_{\sigma,\N}(\rho)\ge c\bigl[1-F(\rho,\tau)\bigr]
\label{eq:no-infid-constant}
\end{equation}
for every pair of finite-dimensional states $\rho,\sigma$ with $\supp\rho\subseteq\supp\sigma$ and every channel $\N$ between finite-dimensional systems. For each fixed $p>0$, the same conclusion holds with $1-F(\rho,\tau)$ replaced by $(\tfrac12\trnorm{\rho-\tau})^p$. Moreover, no function $g\colon (0,\infty)\to[0,\infty)$ with $\lim_{x\downarrow0}g(x)=0$ can satisfy $\tfrac12\trnorm{\rho-\tau}\le g(\delta_{\sigma,\N}(\rho))$ for all such examples with positive loss. These conclusions still hold if both input states are faithful and $\N$ has two Kraus operators.
\end{corollary}
\begin{proof}
The lower bound on the normalized trace distance in \eqref{eq:faithful-main-bounds} is strictly positive for $n\ge4$. Theorem~\ref{thm:count} thus implies that $\widetilde\delta_n>0$ for every such $n$. For every fixed $p>0$, the bounds in \eqref{eq:faithful-main-bounds} imply that
\begin{equation}
\frac{\widetilde\delta_n}{1-\widetilde F_n}
\le\frac{3\ln n}{n-3}\longrightarrow0,
\qquad
\frac{\widetilde\delta_n}{(\tfrac12\trnorm{\widetilde\rho_n-\widetilde\tau_n})^{p}}\longrightarrow0.
\label{eq:vanishing-ratios}
\end{equation}
Neither ratio admits a positive lower bound independent of $n$. Furthermore, $g(\widetilde\delta_n)$ would tend to zero, whereas $\tfrac12\trnorm{\widetilde\rho_n-\widetilde\tau_n}$ tends to one. In particular, for every $\varepsilon>0$, we can arrange that the loss is at most $\varepsilon$ and the normalized trace distance is at least $1-\varepsilon$.
\end{proof}

Figure~\ref{fig:bounds} illustrates how the two choices of $a$ and $t$ lead to different conclusions. Holding them fixed determines the order of the best coefficient depending on the eigenvalue count. Varying them according to \eqref{eq:explicit-sequence} allows the recovery fidelity itself to tend to zero.
\begin{figure}[!t]
\centering
\begingroup
\pgfplotstableread[col sep=space]{
n ratio_lower ratio_upper loss_upper fidelity_upper distance_lower
4 0.333333333333333 1.27397719920257 0.658489821531948 0.75 0.5
5 0.285714285714286 1.01918175936205 0.600856820642064 0.6 0.632455532033676
6 0.25 0.84931813280171 0.554592216665827 0.5 0.707106781186548
7 0.222222222222222 0.727986970972894 0.516261876279981 0.428571428571429 0.755928946018454
8 0.2 0.636988599601283 0.483758969765795 0.375 0.790569415042095
9 0.181818181818182 0.566212088534473 0.455720653077142 0.333333333333333 0.816496580927726
10 0.166666666666667 0.509590879681026 0.431211390142521 0.3 0.836660026534076
11 0.153846153846154 0.46326443607366 0.409557870285121 0.272727272727273 0.852802865422442
12 0.142857142857143 0.424659066400855 0.390257775126962 0.25 0.866025403784439
13 0.133333333333333 0.39199298437002 0.372925857551466 0.230769230769231 0.877058019307029
14 0.125 0.363993485486447 0.357260141900297 0.214285714285714 0.886405260427918
15 0.117647058823529 0.339727253120684 0.343019692139613 0.2 0.894427190999916
16 0.111111111111111 0.318494299800641 0.330009411332768 0.1875 0.901387818865997
17 0.105263157894737 0.299759340988839 0.318069318133185 0.176470588235294 0.90748521297303
18 0.1 0.283106044267237 0.307066785195596 0.166666666666667 0.912870929175277
19 0.0952380952380952 0.268205726147908 0.296890800115397 0.157894736842105 0.917662935482247
20 0.0909090909090909 0.254795439840513 0.287447644343395 0.15 0.921954445729289
21 0.0869565217391304 0.242662323657631 0.278657588610431 0.142857142857143 0.925820099772552
22 0.0833333333333333 0.23163221803683 0.270452331078962 0.136363636363636 0.929320377284585
23 0.08 0.221561252035229 0.262772987220275 0.130434782608696 0.932504808240314
24 0.0769230769230769 0.212329533200427 0.255568495523814 0.125 0.935414346693485
25 0.0740740740740741 0.20383635187241 0.248794340679044 0.12 0.938083151964686
26 0.0714285714285714 0.19599649218501 0.242411521950097 0.115384615384615 0.94053994312596
27 0.0689655172413793 0.188737362844824 0.23638571290566 0.111111111111111 0.942809041582063
28 0.0666666666666667 0.181996742743224 0.230686571913079 0.107142857142857 0.944911182523068
29 0.0645161290322581 0.175720992993457 0.225287172454109 0.103448275862069 0.946864152947999
30 0.0625 0.169863626560342 0.220163529436626 0.1 0.948683298050514
31 0.0606060606060606 0.164384154735815 0.215294202986712 0.0967741935483871 0.950381926622983
32 0.0588235294117647 0.159247149900321 0.21065996520924 0.09375 0.951971638232989
33 0.0571428571428571 0.15442147869122 0.206243518453054 0.0909090909090909 0.953462589245592
34 0.0555555555555556 0.149879670494419 0.20202925595799 0.0882352941176471 0.954863710632231
35 0.0540540540540541 0.145597394194579 0.198003057574104 0.0857142857142857 0.956182887467515
36 0.0526315789473684 0.141553022133618 0.194152114658596 0.0833333333333333 0.957427107756338
37 0.0512820512820513 0.137727264778656 0.190464779368262 0.0810810810810811 0.958602586538822
38 0.05 0.134102863073954 0.186930434445773 0.0789473684210526 0.959714869937393
39 0.0487804878048781 0.13066432812334 0.183539380299197 0.0769230769230769 0.960768922830523
40 0.0476190476190476 0.127397719920257 0.180282736736117 0.075 0.961769203083567
41 0.0465116279069767 0.124290458458787 0.177152357166371 0.0731707317073171 0.962719724682466
42 0.0454545454545455 0.121331161828816 0.174140753454272 0.0714285714285714 0.963624111659432
43 0.0444444444444444 0.118509506902564 0.17124102989981 0.0697674418604651 0.964485644340824
44 0.0434782608695652 0.115816109018415 0.168446825072716 0.0681818181818182 0.965307299163423
45 0.0425531914893617 0.113242417706895 0.165752260424138 0.0666666666666667 0.966091783079296
46 0.0416666666666667 0.110780626017614 0.163151894766528 0.0652173913043478 0.966841563388569
48 0.04 0.106164766600214 0.158213944376497 0.0625 0.968245836551854
49 0.0392156862745098 0.103998138710413 0.15586732189351 0.0612244897959184 0.96890428330361
50 0.0384615384615385 0.101918175936205 0.153596762079791 0.06 0.969535971483266
51 0.0377358490566038 0.0999197803296129 0.151398485014848 0.0588235294117647 0.970142500145332
53 0.0363636363636364 0.0961492225813256 0.147204895124251 0.0566037735849057 0.971285862357264
54 0.0357142857142857 0.0943686814224122 0.145203197804229 0.0555555555555556 0.97182531580755
55 0.0350877192982456 0.092652887214732 0.143260978570058 0.0545454545454545 0.972344869608795
57 0.0338983050847458 0.0894019087159695 0.139544291856358 0.0526315789473684 0.973328526784575
58 0.0333333333333333 0.0878604964967286 0.137764884585641 0.0517241379310345 0.973794568720203
59 0.0327868852459016 0.0863713355391569 0.136035051753017 0.0508474576271186 0.974244600894909
61 0.0317460317460317 0.0835394884722993 0.132715748196213 0.0491803278688525 0.975099826751676
62 0.03125 0.0821920773679074 0.131122392178026 0.0483870967741935 0.975506485486286
64 0.0303030303030303 0.0796235749501603 0.128059358163246 0.046875 0.976281209488332
66 0.0294117647058824 0.07721073934561 0.125150453109749 0.0454545454545455 0.977008420918394
67 0.0289855072463768 0.0760583402508994 0.123750076961358 0.0447761194029851 0.977355554850442
69 0.028169014084507 0.0738537506784096 0.121050699960401 0.0434782608695652 0.978019293843651
71 0.0273972602739726 0.0717733633353558 0.118478241198816 0.0422535211267606 0.978645226255786
72 0.027027027027027 0.0707765110668092 0.117236740864072 0.0416666666666667 0.978945010372561
74 0.0263157894736842 0.0688636323893278 0.114837948116219 0.0405405405405405 0.97952001483352
76 0.0256410256410256 0.0670514315369771 0.112545004737538 0.0394736842105263 0.980064444712425
78 0.025 0.06533216406167 0.110350812789968 0.0384615384615385 0.98058067569092
80 0.024390243902439 0.0636988599601283 0.10824890641133 0.0375 0.981070843517429
82 0.0238095238095238 0.0621452292293934 0.106233382224962 0.0365853658536585 0.981536873554092
84 0.0232558139534884 0.0606655809144079 0.104298838812308 0.0357142857142857 0.981980506061966
86 0.0227272727272727 0.0592547534512821 0.102440323893561 0.0348837209302326 0.982403317924857
88 0.0222222222222222 0.0579080545092075 0.100653288088967 0.0340909090909091 0.982806741383621
90 0.0217391304347826 0.0566212088534473 0.0989335443187794 0.0333333333333333 0.983192080250175
92 0.0212765957446809 0.0553903130088072 0.0972772320514315 0.0326086956521739 0.983560523988141
95 0.0206185567010309 0.0536411452295817 0.0949039717852486 0.0315789473684211 0.984083864633284
97 0.0202020202020202 0.0525351422351573 0.0933912162468714 0.0309278350515464 0.984414630604632
99 0.0198019801980198 0.0514738262304067 0.0919305275190685 0.0303030303030303 0.984731927834662
100 0.0196078431372549 0.0509590879681026 0.0912188462780968 0.03 0.98488578017961
102 0.0192307692307692 0.0499598901648065 0.0898311927597851 0.0294117647058824 0.985184366143778
104 0.0188679245283019 0.0489991230462525 0.088489125700568 0.0288461538461538 0.985471382716843
107 0.018348623853211 0.0476253158580398 0.0865565419141535 0.0280373831775701 0.985881644429203
110 0.0178571428571429 0.046326443607366 0.0847143382729292 0.0272727272727273 0.986269371281129
112 0.0175438596491228 0.0454991856858059 0.0835332272357261 0.0267857142857143 0.986516236923795
115 0.0170940170940171 0.0443122504070457 0.0818277324737489 0.0260869565217391 0.986870327590338
118 0.0166666666666667 0.0431856677695785 0.0801968486368175 0.0254237288135593 0.987206296164303
121 0.016260162601626 0.0421149487339691 0.0786356265973487 0.0247933884297521 0.98752549920002
124 0.0158730158730159 0.0410960386839537 0.0771395527548802 0.0241935483870968 0.987829161147262
127 0.0155038759689922 0.0401252661166162 0.0757045016727924 0.0236220472440945 0.988118390050456
130 0.0151515151515152 0.039199298437002 0.074326694806496 0.0230769230769231 0.988394191060974
133 0.0148148148148148 0.0383151037354155 0.0730026644237959 0.0225563909774436 0.988657478109864
137 0.0143884892086331 0.0371964145752574 0.0713154684911719 0.0218978102189781 0.98899049023791
140 0.0140845070422535 0.0363993485486447 0.0701049474673688 0.0214285714285714 0.989227692986518
144 0.0136986301369863 0.0353882555334046 0.0685590663712661 0.0208333333333333 0.98952850725316
147 0.0134228187919463 0.0346660462368045 0.0674476407261877 0.0204081632653061 0.989743318610787
151 0.0130718954248366 0.0337477403762269 0.0660255260034345 0.0198675496688742 0.990016388920469
155 0.0127388535031847 0.032876830947163 0.0646673703723876 0.0193548387096774 0.990275295708382
158 0.0125 0.0322525873215839 0.0636880933397346 0.0189873417721519 0.990460831243643
162 0.0121951219512195 0.0314562271408041 0.0624316307698701 0.0185185185185185 0.990697472229278
166 0.0119047619047619 0.0306982457639172 0.0612280757657213 0.0180722891566265 0.990922656337705
171 0.0115606936416185 0.0298006362386565 0.059792919406076 0.0175438596491228 0.991189255566704
175 0.0112994350282486 0.0291194788389158 0.0586964990016065 0.0171428571428571 0.991391518451284
179 0.0110497237569061 0.0284687642279903 0.0576430166773686 0.0167597765363128 0.991584703121063
184 0.010752688172043 0.0276951565044036 0.0563826795256484 0.016304347826087 0.991814323436556
188 0.0105263157894737 0.0271058978553737 0.0554167876424698 0.0159574468085106 0.99198919005778
193 0.0102564102564103 0.026403672522333 0.054258907640248 0.0155440414507772 0.992197540084243
198 0.01 0.0257369131152033 0.053152479434321 0.0151515151515152 0.992395326897746
202 0.00980392156862745 0.0252272712713379 0.0523020489944845 0.0148514851485149 0.992546479945138
207 0.00956937799043062 0.0246179168928032 0.0512797322549955 0.0144927536231884 0.992727176205432
213 0.00930232558139535 0.0239244544451186 0.0501088474596714 0.0140845070422535 0.992932773634624
218 0.00909090909090909 0.0233757284257351 0.0491765750175498 0.0137614678899083 0.993095429508208
223 0.00888888888888889 0.0228516089543061 0.0482812318728678 0.0134529147982063 0.993250766524644
229 0.00865800865800866 0.0222528768419662 0.0472524595764182 0.0131004366812227 0.993428187298296
235 0.00843881856540084 0.021684718284299 0.0462701872578517 0.0127659574468085 0.993596518992086
240 0.00826446280991736 0.0212329533200427 0.0454848495708375 0.0125 0.99373034571759
246 0.00806451612903226 0.0207150764097978 0.0445797931611476 0.0121951219512195 0.993883734673619
252 0.0078740157480315 0.0202218603048026 0.0437129668294634 0.0119047619047619 0.994029797388005
259 0.00766283524904215 0.019675323539808 0.0427467428804272 0.0115830115830116 0.99419162560192
265 0.00749063670411985 0.0192298445162651 0.0419546480533152 0.0113207547169811 0.994323511379983
272 0.0072992700729927 0.0187349588118024 0.0410698122907717 0.0110294117647059 0.994470003688042
279 0.00711743772241993 0.0182649060817572 0.0402244914949432 0.010752688172043 0.994609125148144
285 0.00696864111498258 0.0178803817431939 0.0395293563062857 0.0105263157894737 0.99472291830968
293 0.00677966101694915 0.0173921801938917 0.0386419802931419 0.0102389078498294 0.994867374151033
300 0.00662251655629139 0.0169863626560342 0.0379001501710212 0.01 0.99498743710662
307 0.00647249190938511 0.016599051455408 0.0371885067302094 0.00977198697068404 0.99510201136834
315 0.00630914826498423 0.0161774882438421 0.0364097883792678 0.00952380952380952 0.995226703056239
323 0.00615384615384615 0.0157768074204652 0.0356655460537094 0.00928792569659443 0.995345203586879
331 0.00600600600600601 0.0153954948544117 0.0349534774037312 0.00906344410876133 0.995457962895088
339 0.00586510263929619 0.0150321793416232 0.0342714834968774 0.00884955752212389 0.995565388348689
347 0.00573065902578797 0.0146856161291362 0.0336176466456789 0.00864553314121038 0.995667849666137
356 0.00558659217877095 0.0143143505528378 0.0329135562903497 0.00842696629213483 0.995777602533751
365 0.00544959128065395 0.0139613939638637 0.0322406022361648 0.00821917808219178 0.995881931715707
374 0.00531914893617021 0.0136254245904018 0.031596708577561 0.00802139037433155 0.995981229554889
383 0.00519480519480519 0.0133052449002879 0.0309799824740071 0.00783289817232376 0.996075851442889
393 0.00506329113924051 0.0129666890504078 0.0303244956673862 0.00763358778625954 0.99617589421434
402 0.00495049504950495 0.0126763900418166 0.029759619881576 0.00746268656716418 0.996261669157675
412 0.00483091787439614 0.0123687106718696 0.0291580133798988 0.00728155339805825 0.996352571433397
423 0.00470588235294118 0.0120470657134994 0.0285258187352354 0.00709219858156028 0.996447590904027
433 0.00459770114942529 0.0117688424868597 0.0279761975368888 0.0069284064665127 0.996529775537835
444 0.00448430493273543 0.011477272064888 0.0273973812503665 0.00675675675675676 0.996615895540124
455 0.00437636761487965 0.0111997995534291 0.0268437987201855 0.00659340659340659 0.996697844588115
466 0.00427350427350427 0.0109354266025971 0.0263137923587293 0.00643776824034335 0.996775918529163
478 0.00416666666666667 0.0106608970644566 0.0257607170756474 0.00627615062761506 0.996856985415854
490 0.0040650406504065 0.0103998138710413 0.0252321091198492 0.00612244897959184 0.99693407556388
502 0.00396825396825397 0.0101512127426499 0.0247263385664829 0.00597609561752988 0.997007474587062
514 0.00387596899224806 0.0099142194490472 0.0242419190181986 0.00583657587548638 0.997077441387836
527 0.00378071833648393 0.00966965616093028 0.0237396524477083 0.00569259962049336 0.997149637907725
540 0.003690036900369 0.00943686814224122 0.0232592749265652 0.00555555555555556 0.997218353443439
553 0.0036036036036036 0.00921502494902398 0.0227993500197381 0.0054249547920434 0.997283833824632
567 0.00351493848857645 0.00898749346880116 0.0223254171453925 0.00529100529100529 0.997350988724128
581 0.00343053173241852 0.00877092736111921 0.0218721901106204 0.00516351118760757 0.997414903043058
596 0.00334448160535117 0.00855018254498366 0.021408022232032 0.00503355704697987 0.99748004639342
611 0.0032626427406199 0.00834027626319192 0.0209645376168657 0.00490998363338789 0.997541987270016
626 0.00318471337579618 0.00814042938787581 0.0205403498163843 0.00479233226837061 0.997600956160142
641 0.0031104199066874 0.00794993572045282 0.0201341951588199 0.0046801872074883 0.997657161951194
657 0.00303490136570561 0.00775632997992429 0.0197195413631656 0.0045662100456621 0.997714282725439
673 0.00296296296296296 0.00757192986153085 0.0193228144229852 0.00445765230312036 0.997768684463929
690 0.00289017341040462 0.00738537506784096 0.0189196317990572 0.00434782608695652 0.997823718856714
707 0.00282087447108604 0.00720779179181083 0.0185340961694145 0.00424328147100424 0.997876103796957
725 0.00275103163686382 0.00702883971973829 0.0181438271222332 0.00413793103448276 0.997928889733891
743 0.00268456375838926 0.00685855827296132 0.0177707848635073 0.00403768506056528 0.997979115482601
761 0.00262123197903014 0.00669633219028943 0.0174138260551649 0.00394218134034166 0.998026962892115
780 0.00255754475703325 0.006533216406167 0.0170533335632232 0.00384615384615385 0.99807507039994
800 0.00249376558603491 0.00636988599601282 0.0166907442241833 0.00375 0.998123238883856
819 0.00243605359317905 0.00622211086301619 0.0163612538682279 0.00366300366300366 0.998166817890174
840 0.00237529691211401 0.00606655809144079 0.016012914435783 0.00357142857142857 0.998212688473039
861 0.00231749710312862 0.00591859325994223 0.0156800971073938 0.00348432055749129 0.998256319510429
882 0.00226244343891403 0.00577767437280075 0.0153617626522612 0.00340136054421769 0.998297871106506
904 0.0022075055187638 0.00563706725310869 0.0150427720403609 0.00331858407079646 0.998339329050601
926 0.0021551724137931 0.00550314124925514 0.0147376443007925 0.00323974082073434 0.998378815469993
949 0.00210304942166141 0.00536976690917836 0.0144324876520487 0.00316122233930453 0.998418137686158
973 0.00205128205128205 0.00523731633793449 0.0141281435005841 0.00308324768756423 0.998457186018727
997 0.002002002002002 0.00511124252438341 0.0138372176534292 0.00300902708124373 0.998494352972893
1000 0.00199600798403194 0.00509590879681026 0.0138017502542417 0.003 0.998498873309329
1022 0.001953125 0.00498621212995133 0.0135474812784771 0.00293542074363992 0.998531210957554
1047 0.00190657769304099 0.0048671526235055 0.0132704260325358 0.00286532951289398 0.99856630750647
1073 0.00186046511627907 0.0047492160268502 0.0129948452991682 0.00279589934762349 0.998601071826171
1100 0.00181488203266788 0.0046326443607366 0.0127213130277178 0.00272727272727273 0.998635432614289
1127 0.00177147918511957 0.00452165820480059 0.0124598069367187 0.00266193433895297 0.998668145912869
1155 0.0017286084701815 0.00441204224832057 0.0122004696910112 0.0025974025974026 0.998700454291775
1184 0.00168634064080944 0.00430397702433299 0.0119437450795363 0.00253378378378378 0.998732304582272
1213 0.00164609053497942 0.00420107897511151 0.0116982971779164 0.00247320692497939 0.998762630996485
1243 0.00160642570281125 0.00409968527498814 0.0114554612967413 0.00241351568785197 0.99879251314382
1274 0.00156739811912226 0.00399992841193898 0.0112155765515698 0.00235478806907378 0.998821912019819
1306 0.00152905198776758 0.00390192097764951 0.0109789394480144 0.00229709035222052 0.998850794487234
1338 0.00149253731343284 0.00380860149238435 0.0107527159138038 0.00224215246636771 0.998878294655376
1372 0.00145560407569141 0.00371421923965762 0.0105229953698258 0.0021865889212828 0.998906107238672
1406 0.00142045454545455 0.00362440170470147 0.0103035040121259 0.00213371266002845 0.998932573970822
1440 0.0013869625520111 0.00353882555334046 0.0100935585204438 0.00208333333333333 0.998957790232734
1476 0.0013531799729364 0.0034525127349663 0.00988097637588696 0.00203252032520325 0.998983222919583
1513 0.00132013201320132 0.00336808248302066 0.00967220516408616 0.00198281559814937 0.999008100268386
1550 0.00128865979381443 0.0032876830947163 0.00947262331769296 0.00193548387096774 0.999031789348583
1589 0.00125707102451289 0.0032069910615546 0.00927153323807339 0.00188797986154814 0.999055564089632
1628 0.00122699386503067 0.00313016510860581 0.00907933200389122 0.00184275184275184 0.999078199220285
1669 0.00119688809096349 0.00305327069910741 0.00888621307167565 0.00179748352306771 0.999100854006707
1710 0.00116822429906542 0.00298006362386565 0.00870164381878845 0.00175438596491228 0.999122421945923
1753 0.00113960113960114 0.00290696451614961 0.00851663760154336 0.00171135196805476 0.999143957611687
1796 0.00111234705228031 0.002837365699783 0.00833981549032682 0.00167037861915367 0.999164461628238
1841 0.0010851871947911 0.00276801129647488 0.00816294336134486 0.00162954915806627 0.999184893221437
1887 0.00105876124933827 0.00270053460350305 0.00799020116550889 0.00158982511923688 0.999204771245996
1933 0.00103359173126615 0.00263626942411291 0.00782506158692886 0.00155199172271081 0.999223702819989
1981 0.00100857286938981 0.00257239212357913 0.00766030560035767 0.00151438667339727 0.999242519775156
2031 0.000983767830791933 0.00250906390783371 0.00749634754010637 0.00147710487444609 0.999261174631314
2081 0.000960153624579933 0.00244877885478629 0.00733968215122839 0.00144161460836136 0.999278932726813
2133 0.000936768149882904 0.00238908054233955 0.0071839641732434 0.00140646976090014 0.99929651767586
2186 0.000914076782449726 0.0023311568146433 0.0070323122966683 0.00137236962488564 0.999313579601075
2240 0.000892060660124889 0.00227495928429029 0.00688463699879738 0.00133928571428571 0.999330132781812
2296 0.000870322019147084 0.00221947247247834 0.00673829182546663 0.00130662020905923 0.999346476348889
2353 0.000849256900212314 0.00216570709596696 0.00659596482186452 0.00127496812579686 0.999362312614501
2411 0.000828843762950684 0.00211360796217763 0.00645754634941801 0.0012442969722107 0.999377657859024
2471 0.000808734330772341 0.00206228603675041 0.00632069744697923 0.00121408336705787 0.999392773954736
2532 0.000789265982636148 0.00201260221043059 0.00618773663673973 0.00118483412322275 0.999407407355367
2595 0.000770119368502118 0.0019637413475184 0.00605650639277216 0.00115606936416185 0.999421798159235
2660 0.000751314800901578 0.00191575518677077 0.00592715877144955 0.00112781954887218 0.999435931138724
2726 0.000733137829912023 0.00186937226588784 0.0058016822925129 0.00110051357300073 0.999449591738873
2793 0.000715563506261181 0.0018245287493055 0.00567993888152234 0.00107411385606874 0.99946279877939
2863 0.000698080279232112 0.0017799192444325 0.00555839959378773 0.00104785190359762 0.999475936727044
2934 0.000681198910081744 0.00173684689734501 0.00544063014729693 0.00102249488752556 0.999488621802407
3006 0.000664893617021277 0.00169524577405531 0.00532648369080295 0.000998003992015968 0.999500873440331
3081 0.000648718780408693 0.0016539788370043 0.005212856610853 0.000973709834469328 0.999513026511176
3158 0.000632911392405063 0.00161365066396778 0.0051014223606692 0.000949968334388854 0.999524902974214
3236 0.000617665225447807 0.00157475549963234 0.00499357157466133 0.000927070457354759 0.999536357289041
3316 0.000602772754671489 0.00153676381085955 0.00488786055348567 0.000904704463208685 0.999547545410818
3399 0.000588062334607468 0.00149923765719631 0.00478308156536496 0.00088261253309797 0.999558596314844
3483 0.000573888091822095 0.00146308033213042 0.00468177456211969 0.000861326442721792 0.999569244003275
3570 0.000559910414333707 0.00142742543328018 0.00458153055184838 0.000840336134453782 0.999579743625063
3658 0.000546448087431694 0.00139308605708318 0.00448465354929259 0.000820120284308365 0.999589855748692
3749 0.000533191149026926 0.0013592714848787 0.00438893129239719 0.000800213390237397 0.999599813230156
3842 0.000520291363163372 0.00132636876543734 0.00429547229810568 0.000780843310775638 0.999609502100307
3938 0.00050761421319797 0.00129403473763592 0.00420331549157911 0.000761808024377857 0.999619023416232
4035 0.000495417389150359 0.00126292659152671 0.0041143523838364 0.000743494423791822 0.99962818366441
4136 0.000483325277912035 0.00123208626615335 0.00402585732491934 0.000725338491295938 0.999637264966
4238 0.000471698113207547 0.0012024324673927 0.00394048036511104 0.000707881075979236 0.999645996802879
4343 0.00046029919447641 0.00117336145448083 0.00385650182542031 0.000690766751093714 0.999654556959006
4451 0.00044913541432742 0.00114489076540334 0.00377398263303889 0.000674005841383959 0.999662940274679
4562 0.000438212094653812 0.00111703393178655 0.00369297287634077 0.000657606313020605 0.999671142769951
4675 0.00042762454564892 0.00109003396723214 0.00361419401266258 0.000641711229946524 0.999679092894342
4791 0.000417275192989777 0.00106364199474228 0.00353693470137 0.000626174076393237 0.999686863934706
4910 0.000407166123778502 0.00103786329873936 0.00346122186047793 0.000610997963340122 0.999694454339255
5032 0.000397298371076679 0.00101270047631364 0.00338707482942238 0.000596184419713831 0.999701863347411
5157 0.000387672029463074 0.000988153732171856 0.00331450611024332 0.00058173356602676 0.999709090902935
5285 0.000378286362776622 0.000964221153606482 0.0032435220654793 0.000567644276253548 0.999716137572934
5416 0.000369139904023625 0.00094089896543764 0.0031741235716635 0.000553914327917282 0.99972300447278
5551 0.000360165676211057 0.000918016356838454 0.00310581203533815 0.000540443163393983 0.999729741898582
5689 0.000351432085749429 0.000895747723116586 0.00303911794945719 0.000527333450518545 0.999736298505502
5830 0.000342935528120713 0.000874083841648415 0.00297402608288888 0.000514579759862779 0.999742677012509
5975 0.000334616028107746 0.000852871765156529 0.0029100870506987 0.000502092050209205 0.999748922454929
6123 0.000326530612244898 0.000832256867027643 0.00284774923227551 0.000489955903968643 0.999754992033564
6275 0.00031862354628007 0.000812097019411994 0.00278659319000127 0.00047808764940239 0.999760927597492
6431 0.000310896937665164 0.000792397573753733 0.00272664364496589 0.000466490436946043 0.999766727573514
6591 0.000303352040042469 0.000773161704871834 0.00266791898310619 0.000455166135639508 0.999772391029258
6754 0.00029603315571344 0.000754502338882182 0.00261077447249736 0.000444181225940184 0.999777884719431
6922 0.000288850375505488 0.000736190233575594 0.00255451699489817 0.000433400751227969 0.99978327613977
7094 0.00028184892897407 0.000718340681817065 0.00249950815050592 0.000422892585283338 0.999788531347863
7270 0.000275027502750275 0.000700950315929884 0.00244574668552371 0.000412654745529574 0.99979365133735
7450 0.000268384326355341 0.000684014603598693 0.00239322769918029 0.000402684563758389 0.999798637444681
7635 0.000261882938326568 0.000667440575875607 0.00234167068563807 0.000392927308447937 0.999803517043
7825 0.00025552574421873 0.000651234351030065 0.0022911013173149 0.000383386581469649 0.999808288332584
8019 0.000249345468146116 0.00063547933617786 0.00224178788633382 0.000374111485222596 0.99981292675919
8218 0.00024330900243309 0.000620091116671971 0.00219347427907495 0.000365052324166464 0.999817457176976
8422 0.000237416904083571 0.000605071099122567 0.00214617190811139 0.000356209926383282 0.999821879173294
8632 0.000231642344220524 0.000590350880075331 0.00209967146341813 0.000347544022242817 0.999826212887898
8846 0.000226039783001808 0.000576069273887662 0.00205441867454089 0.000339136332805788 0.999830417454477
9066 0.000220555800617556 0.000562090094508081 0.00200998936011843 0.000330906684315023 0.999834532968173
9291 0.000215215753793178 0.000548477967582635 0.00196659530481608 0.000322893122376493 0.999838540404211
9521 0.000210017851517379 0.000535228316018303 0.00192422925172717 0.000315092952420964 0.999842441111388
9758 0.000204918032786885 0.000522228817053726 0.00188253776612136 0.000307440049190408 0.999846268158665
10000 0.0001999600079984 0.000509590879681026 0.00184188394126315 0.0003 0.999849988748312
}\PetzPlotData
\setlength{\fboxsep}{1pt}
\resizebox{\linewidth}{!}{\colorbox{white}{%
\begin{tikzpicture}
\begin{loglogaxis}[
name=countplot,width=207pt,height=163pt,
title={(a) Fixed reference parameters},title style={font=\small},
xlabel={Number of other levels $n$},ylabel={$\delta/(1-\sqrt F)$},
xmin=4,xmax=10000,ymin=0.00007,ymax=1.6,
grid=major,grid style={gray!20},axis line style={black!60},tick align=outside,minor tick num=0,tick label style={font=\small},
label style={font=\small},legend style={font=\footnotesize,draw=none,fill=white,at={(0.97,0.97)},anchor=north east},
legend cell align=left]
\addplot[black,thick] table[x=n,y=ratio_lower] {\PetzPlotData};
\addlegendentry{Lower bound}
\addplot[deepblue,thick,dashed] table[x=n,y=ratio_upper] {\PetzPlotData};
\addlegendentry{Upper bound}
\end{loglogaxis}
\begin{semilogxaxis}[
at={(countplot.east)},anchor=west,xshift=53pt,
width=207pt,height=163pt,
title={(b) Full-rank states},title style={font=\small},
xlabel={Number of other levels $n$},ylabel={Bound},xmin=4,xmax=10000,ymin=0,ymax=1.04,
grid=major,grid style={gray!20},axis line style={black!60},tick align=outside,minor tick num=0,tick label style={font=\small},
label style={font=\small},legend style={font=\footnotesize,draw=none,fill=white,at={(0.985,0.54)},anchor=east},
legend cell align=left]
\addplot[deepblue,thick] table[x=n,y=loss_upper] {\PetzPlotData};
\addlegendentry{Upper bound on loss}
\addplot[rust,thick,dashed] table[x=n,y=fidelity_upper] {\PetzPlotData};
\addlegendentry{Upper bound on fidelity}
\addplot[teal,thick,dashdotted] table[x=n,y=distance_lower] {\PetzPlotData};
\addlegendentry{Lower bound on distance}
\end{semilogxaxis}
\end{tikzpicture}%
}}
\endgroup
\caption{Bounds for systems of dimension $n+1$. (a) With $a=1/2$ and $t=10^{-4}$, the ratio $\delta_{n,a,t}/(1-\sqrt{F_{n,a,t}})$ lies between the two curves in \eqref{eq:order-sandwich}. Both decrease as $1/n$ for large $n$. (b) For the faithful states in \eqref{eq:explicit-sequence}, the upper bounds on the loss and fidelity are $(1-1/n)B_n$ and $3/n$, respectively, and the lower bound on the normalized trace distance is $\sqrt{1-3/n}$, by \eqref{eq:mix-loss}, \eqref{eq:Bn}, and \eqref{eq:faithful-main-bounds}.}
\label{fig:bounds}
\end{figure}

\section{Observing the error in Petz recovery}\label{sec:interpretation}
The target state $\widetilde\rho_n$ and its reconstruction $\widetilde\tau_n$ in Theorem~\ref{thm:faithful-counterexample} become almost perfectly distinguishable. We show that the very measurement responsible for the noise suffices to distinguish them. We describe how to implement the recovery operation and how to reduce the range of populations in the reference state. We then ask why the same failure cannot occur in a classical experiment and what changes if we average rotated Petz channels.

\subsection{Measuring the population of a single level}\label{sec:population}
In the example of Section~\ref{sec:construction}, the noise and the test of the recovered state use the same projectors $P_0$ and $P_L$ in \eqref{eq:family-projectors}. The difference is what we do with the measurement outcome. We discard the outcome of the noise measurement to implement $\N_n$ in \eqref{eq:pinching}. We keep the final readout to decide whether the state is the target or its reconstruction.

First consider the pure input state $\rho_n$ in \eqref{eq:family-C-rho}. The probability of observing level zero is zero for $\rho_n$ and at least $L(a,t)$ for the recovered state $\tau_{n,a,t}$, by \eqref{eq:phi-zero-bound}. For the faithful input state $\widetilde\rho_n$ in \eqref{eq:explicit-sequence}, the probability of observing level zero is positive, but it is at most $1/n$. In fact, let $\ket{\phi_n}$ denote the state vector in \eqref{eq:B-phi} for the choice $a=a_n$ and $t=t_n$ in \eqref{eq:explicit-sequence}. Using \eqref{eq:family-reference} and \eqref{eq:faithful-recovered}, we obtain
\begin{align}
\Tr[P_0\widetilde\rho_n]&=\frac{1}{n Z_{t_n}},
\label{eq:population-before}\\
\Tr[P_0\widetilde\tau_n]&=\frac{1}{n Z_{t_n}}+
\left(1-\frac1n\right)|\langle0|\phi_n\rangle|^2.
\label{eq:population-after}
\end{align}
The contribution from the reference state is the same in both probabilities. Subtracting \eqref{eq:population-before} from \eqref{eq:population-after} thus gives
\begin{equation}
\Tr[P_0(\widetilde\tau_n-\widetilde\rho_n)]
\ge\left(1-\frac1n\right)L(a_n,t_n)\longrightarrow1,
\label{eq:population-witness}
\end{equation}
where we used $a_n\to1$ and $t_n\to0$ in \eqref{eq:family-error-bound}. If we are given either state with equal prior probabilities, we decide in favor of the recovered state upon observing level zero and in favor of the input state otherwise. The probability of a correct decision is
\begin{equation}
\frac12\Tr[P_0\widetilde\tau_n]+\frac12\Tr[P_L\widetilde\rho_n]
=\frac12\left(1+\Tr[P_0(\widetilde\tau_n-\widetilde\rho_n)]\right)
\longrightarrow1 .
\label{eq:population-decision}
\end{equation}
One can estimate the two probabilities using independent preparations of the target and recovered states. If each probability changes by at most $\varepsilon$, the success probability of this decision rule changes by at most $\varepsilon$. The measurement reveals a recovery error directly. Establishing a small loss of relative entropy requires further information about the states and channel.

\subsection{State preparation, noise, and recovery}\label{sec:implementation}
The decision rule in \eqref{eq:population-decision} requires resolving just one level. We describe how one could implement all the operations leading to this test, assuming ideal control and a known reference state.

The reference state $\sigma_{n,a,t}$ in \eqref{eq:family-reference} can be prepared by selecting a pure state at random. Recalling the weights $b=a/n$ and $q_j=t^j$ in \eqref{eq:family-weights}, define the normalized state vectors
\begin{equation}
\ket{\chi_j}\coloneqq
\frac{\sqrt b\ket0+\sqrt{q_j}\ket j}{\sqrt{b+q_j}},
\qquad 1\le j\le n .
\label{eq:reference-ensemble-vectors}
\end{equation}
The required mixture is
\begin{equation}
\sigma_{n,a,t}
=\frac{1-a}{Z_t}\ketbra00+
\sum_{j=1}^n\frac{b+q_j}{Z_t}\ketbra{\chi_j}{\chi_j}.
\label{eq:reference-ensemble}
\end{equation}
Indeed, the probabilities sum to one since $nb=a$ and $Z_t=1+\sum_{j=1}^n q_j$. Each term in the sum contributes $b/Z_t$ to the population of level zero, $q_j/Z_t$ to the population of level $j$, and $\sqrt{bq_j}/Z_t$ to each of the two corresponding off-diagonal entries. This gives exactly the matrix in \eqref{eq:family-reference}. For $a=a_n$ and $t=t_n$, choosing this preparation with probability $1/n$ and the state $\ket{\psi_n}$ in \eqref{eq:family-C-rho} otherwise gives the faithful target state in \eqref{eq:explicit-sequence}.

To implement $\N_n$ without a measurement, apply a relative phase flip with probability $1/2$ and otherwise do nothing. Indeed, the operator $P_0-P_L$ is unitary and self-adjoint, and expanding the product gives
\begin{equation}
\N_n(X)=\tfrac12\bigl[X+(P_0-P_L)X(P_0-P_L)\bigr].
\label{eq:random-phase-flip}
\end{equation}
The cross terms cancel, and all coherences within the range of $P_L$ survive.

For the recovery step, perform the two-outcome measurement $\{P_0,P_L\}$ on the noisy output and retain the outcome $i\in\{0,L\}$. For $\sigma=\sigma_{n,a,t}$ and $B$ as in \eqref{eq:B-phi}, we have $P_i B^\dagger B P_i=P_i$ by \eqref{eq:B-gram}. Thus $B$ preserves inner products on the range of $P_i$. Completing orthonormal bases of this subspace and its image gives a unitary $U_i$ such that $U_iP_i=BP_i$. Apply $U_i$ on outcome $i$ and then forget $i$. By \eqref{eq:petz-family} the resulting channel is
\begin{equation}
\sum_{i\in\{0,L\}} U_iP_i X P_i U_i^\dagger=B\N_n(X)B^\dagger=\R_{\sigma,\N_n}(X).
\label{eq:conditional-recovery}
\end{equation}
Both outcomes are used. The measurement must preserve coherence within the range of $P_L$. Resolving every level and then combining outcomes would destroy that coherence.

The readout requires only a binary measurement, but the populations of the output reference state can differ substantially. For a strictly positive operator $X$, define its condition number as $\kappa(X)\coloneqq\lambda_{\max}(X)/\lambda_{\min}(X)$. The eigenvalues in \eqref{eq:pinching-states} give
\begin{equation}
\kappa(\nu_{n,t})=t^{-n},\qquad
\kappa(\nu_{n,t_n})=n^{4n}.
\label{eq:condition-range}
\end{equation}
For $n=10$, the ratio is already $10^{40}$. Table~\ref{tab:numerical-check} gives the loss and recovery accuracy in this case. For the faithful state, the probability of observing level zero increases from about $0.100$ to $0.910$ after recovery. Thus the simple test in \eqref{eq:population-decision} identifies the state correctly about $90.5\%$ of the time. These values assume ideal preparations. The population ratio quantifies a challenge for calibrating the reference state. It does not by itself specify the accuracy needed for the decision rule in \eqref{eq:population-decision}.

\begin{table}[!t]
\centering
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrr@{}}
\toprule
Input state & Relative entropy loss & Fidelity & Trace distance \\
\midrule
Pure $\rho_{10}$ & $0.265680$ & $0.066914$ & $0.965964$ \\
Faithful $\widetilde\rho_{10}$ & $0.239111$ & $0.191597$ & $0.869367$ \\
\bottomrule
\end{tabular}
\caption{Ordinary Petz recovery for an eleven-level system. Both rows use the same noise $\N_{10}$ and reference state $\sigma_{10}$, with $a=0.9$ and $t=10^{-4}$ in \eqref{eq:family-reference}. Fidelity and normalized trace distance compare each input state with its own reconstruction. The loss is in nats. Appendix~\ref{app:numerics} explains the numerical calculation.}
\label{tab:numerical-check}
\end{table}

\subsection{How large a range of populations is needed?}\label{sec:range}
The ratio $n^{4n}$ in \eqref{eq:condition-range} results from our choice of parameters for the explicit rates in Theorem~\ref{thm:faithful-counterexample}. If we ask only for vanishing loss and fidelity, we can take this ratio to be $n$. To see this, for $n\ge4$ choose
\begin{equation}
a=1-\frac1{\ln n},\qquad t=\exp\!\left(-\frac{\ln n}{n}\right),\qquad
\kappa(\nu_{n,t})=n .
\label{eq:moderate-sequence}
\end{equation}
By \eqref{eq:u-outside-zero} and $e^x-1\ge x$ for $x\ge0$,
\begin{equation}
\norm{P_L\ket u}^2\le\frac{at}{n(1-t)}
=\frac{a}{n(e^{(\ln n)/n}-1)}\le\frac1{\ln n}.
\label{eq:moderate-population}
\end{equation}
Thus \eqref{eq:u-phi-overlap} and Cauchy--Schwarz give $|\langle0|\phi\rangle|\ge\sqrt a-1/\sqrt{\ln n}\to1$. The fidelity tends to zero by \eqref{eq:fidelity-zero-population}. Using the same exponential inequality for $\sqrt t$ in \eqref{eq:family-loss-bound} gives
\begin{equation}
\delta_{n,a,t}
\le\left(\frac2n+\frac{8}{n(e^{(\ln n)/(2n)}-1)}\right)\ln\ln n
\le\left(\frac2n+\frac{16}{\ln n}\right)\ln\ln n\longrightarrow0 .
\label{eq:moderate-loss}
\end{equation}
Mixing the target with the reference state with probability $1/n$ again gives faithful states with the same limits by Lemma~\ref{lem:mixing} and \eqref{eq:fvdg}. The bound in \eqref{eq:moderate-loss} tends to zero slowly, so this choice need not be favorable for a system with few levels.

In fact, the condition number can diverge arbitrarily slowly. For any sequence $K_n\to\infty$, let $c_n\coloneqq\min\{n,\ln K_n\}$ and, once $c_n>1$, take $a=1-1/c_n$ and $t=K_n^{-1/n}$. Then $\kappa(\nu_{n,t})=K_n$. Replacing $\ln n$ in the exponents in \eqref{eq:moderate-population} and \eqref{eq:moderate-loss} by $\ln K_n$ gives
\begin{equation}
\norm{P_L\ket u}^2\le\frac1{\ln K_n},\qquad
\delta_{n,a,t}\le\left(\frac2n+\frac{16}{\ln K_n}\right)\ln c_n
\le\frac{18\ln c_n}{c_n}.
\label{eq:slow-range}
\end{equation}
Both bounds vanish, so the same argument applies. This construction prescribes the condition number of the output reference state alone. It gives a sufficient range of populations for failure of recovery.

\subsection{Recovery by Bayes' rule}\label{sec:classical}
Could a classical system with widely differing populations exhibit the same effect? In the classical setting, the Petz channel uses Bayes' rule to infer the input from the output. The chain rule for relative entropy then gives a bound independent of all the populations.

Let $p$ and $q$ be probability distributions on a finite input alphabet, with $\supp p\subseteq\supp q$. Let $W(y|x)$ be the transition probabilities of a classical channel with a finite output alphabet. The induced joint probability distributions are
\begin{equation}
p_{XY}(x,y)\coloneqq p(x)W(y|x),\qquad
q_{XY}(x,y)\coloneqq q(x)W(y|x).
\label{eq:classical-joints}
\end{equation}
Write $p_Y$ and $q_Y$ for the respective output distributions. Given the output $y$, the classical Petz channel $R_q$ selects $x$ according to the conditional probability distribution determined by $q$,
\begin{equation}
R_q(x|y)\coloneqq q_{X|Y}(x|y)=\frac{q(x)W(y|x)}{q_Y(y)}
\quad\text{if }q_Y(y)>0 .
\label{eq:classical-petz}
\end{equation}
When $q_Y(y)=0$, we also have $p_Y(y)=0$, so the choice of $R_q(\cdot|y)$ is immaterial. Denote the recovered distribution by $r(x)\coloneqq\sum_y R_q(x|y)p_Y(y)$.

Since the two joint distributions in \eqref{eq:classical-joints} have the same conditional distribution of $Y$ given $X$ on $\supp p$, their relative entropy equals $\D(p\|q)$. Applying the chain rule in the other order gives
\begin{align}
\D(p\|q)-\D(p_Y\|q_Y)
&=\sum_{y:p_Y(y)>0}p_Y(y)\D(p_{X|Y=y}\|q_{X|Y=y})\label{eq:classical-chain}\\
&=\D\bigl(p_{XY}\|q_{X|Y}p_Y\bigr)\label{eq:classical-conditional}\\
&\ge\D(p\|r)\label{eq:classical-marginal}\\
&\ge-\ln F(p,r).
\label{eq:classical-comparison}
\end{align}
Discarding $Y$ gives \eqref{eq:classical-marginal}, because the $X$ marginal of $q_{X|Y}p_Y$ is $r$. For the last step, apply Jensen's inequality to $-2\ln x$ with the values $\sqrt{r(x)/p(x)}$ weighted by $p(x)$ on $\supp p$. The resulting average inside the logarithm is $\sum_x\sqrt{p(x)r(x)}=\sqrt{F(p,r)}$.

The guarantee in \eqref{eq:classical-comparison} holds for arbitrary classical transition probabilities. It is the coherence between level zero and the other levels in \eqref{eq:family-reference} that the classical model omits. In particular, merely requiring the input states to commute would not justify applying the classical chain rule to a general quantum channel.

\subsection{Averaging rotated Petz channels}\label{sec:rotated}
What if we keep the two input states and the noise fixed but change the recovery channel? We compare the ordinary Petz channel with an average of rotated Petz channels. The comparison is particularly informative for the faithful sequence in \eqref{eq:explicit-sequence}.

For a real parameter $s$, the rotated Petz channel is defined on the support of $\nu=\N(\sigma)$ by
\begin{equation}
\R_{\sigma,\N}^{(s)}(X)
\coloneqq\sigma^{1/2+is}\N^\dagger\!\left(
\nu^{-1/2-is}X\nu^{-1/2+is}\right)\sigma^{1/2-is}.
\label{eq:rotated-petz}
\end{equation}
The powers are as in \eqref{eq:support-powers}, and we can complete the channel as in \eqref{eq:petz-completion}. Setting $s=0$ gives \eqref{eq:intro-petz}. The average uses the same probability density $w$ that appeared in Lemma~\ref{lem:integrated},
\begin{equation}
\overline\R_{\sigma,\N}\coloneqq\int_{\RR}w(s)\R_{\sigma,\N}^{(s)}\,\dd s,
\qquad w(s)=\frac{\pi}{\cosh(2\pi s)+1}.
\label{eq:averaged-petz}
\end{equation}
The universal recovery theorem of \citet[Theorem~2.1 and Remark~2.2, Eqs.~(20)--(21)]{JungeEtAl2018} implies that
\begin{equation}
\delta_{\sigma,\N}(\rho)
\ge-\ln F\!\left(\rho,(\overline\R_{\sigma,\N}\circ\N)(\rho)\right).
\label{eq:universal-comparison}
\end{equation}
Here we have substituted $t=-2s$ in their integral and used the fidelity convention in \eqref{eq:distances}. Thus the proposed inequality \eqref{eq:proposed} holds for the average in \eqref{eq:averaged-petz}.

Inserting the bound on the loss from \eqref{eq:faithful-main-bounds} into \eqref{eq:universal-comparison} gives
\begin{equation}
F\!\left(\widetilde\rho_n,
(\overline\R_{\sigma_n,\N_n}\circ\N_n)(\widetilde\rho_n)\right)
\ge\exp\!\left(-\frac{3\ln n}{n}\right)\longrightarrow1.
\label{eq:averaged-success}
\end{equation}
In comparison, the fidelity for $s=0$ is at most $3/n$. Thus even when the averaged channel recovers the input state with fidelity approaching one, the ordinary Petz channel can have fidelity approaching zero.

\section{Recovering a missing classical register}\label{sec:cmi}
In the examples so far, we have been free to choose the reference state $\sigma$ independently of the state $\rho$ to be recovered. This freedom is absent in an important application of recovery. Suppose that we lose system $E$ of a tripartite state $\omega_{XEB}$. We would like to reconstruct the joint state by acting on system $B$ alone, leaving $X$ untouched. The reference state for Petz recovery is now the marginal $\omega_{EB}$ of the very state that we are trying to reconstruct. Does this restriction prevent the poor recovery seen in Theorem~\ref{thm:faithful-counterexample}?

For a subsystem $Y$, the von Neumann entropy is defined as $H(Y)_\omega\coloneqq-\Tr[\omega_Y\ln\omega_Y]$. The conditional mutual information is defined as
\begin{equation}
I(E;X|B)_\omega
\coloneqq H(EB)_\omega+H(XB)_\omega-H(B)_\omega-H(XEB)_\omega.
\label{eq:cmi-definition}
\end{equation}
We can view $I(E;X|B)_\omega$ as a loss of relative entropy. Indeed, expanding the two relative entropies using \eqref{eq:relative-entropy} gives
\begin{equation}
I(E;X|B)_\omega
=\D(\omega_{XEB}\|\omega_X\otimes\omega_{EB})
-\D(\omega_{XB}\|\omega_X\otimes\omega_B).
\label{eq:cmi-as-loss}
\end{equation}
Both are finite because the support of a joint state lies in the tensor product of its marginal supports. For the channel $\id_X\otimes\Tr_E$ and reference state $\omega_X\otimes\omega_{EB}$ in \eqref{eq:cmi-as-loss}, the factors $\omega_X^{1/2}$ and $\omega_X^{-1/2}$ in the Petz formula cancel on $\supp\omega_X$. The resulting reconstruction is
\begin{equation}
\tau_\omega\coloneqq
(\id_X\otimes\R_{\omega_{EB},\Tr_E})(\omega_{XB}),\qquad
\R_{\omega_{EB},\Tr_E}\colon B\to EB .
\label{eq:cmi-reconstruction}
\end{equation}
Thus $I(E;X|B)_\omega=0$ implies exact recovery. For small positive conditional mutual information, the theorem of Fawzi and Renner \citep{FawziRenner2015} guarantees high fidelity for a suitable recovery channel acting on $B$.

Three-qubit examples already show that $I(E;X|B)_\omega\ge-\ln F(\omega,\tau_\omega)$ need not hold for the ordinary Petz channel \citep{QIQCOP2026,Zhang2026}. We show that the fidelity can in fact approach zero as the conditional mutual information tends to zero.

\begin{corollary}\label{cor:cmi}
There is a sequence of faithful tripartite states $\omega^{(n)}_{XEB}$ on finite-dimensional systems, with the dimensions allowed to depend on $n$, such that
\begin{equation}
I(E;X|B)_{\omega^{(n)}}\longrightarrow0,\qquad
F(\omega^{(n)},\tau_{\omega^{(n)}})\longrightarrow0,\qquad
\tfrac12\trnorm{\omega^{(n)}-\tau_{\omega^{(n)}}}\longrightarrow1 .
\label{eq:cmi-separation}
\end{equation}
For each $n$, the systems $X$ and $E$ can both be classical registers, meaning that the state is block diagonal in a product basis of $X$ and $E$. The recovered state $\tau_{\omega^{(n)}}$ in \eqref{eq:cmi-reconstruction} uses the marginal $\omega^{(n)}_{EB}$ as its reference state.
\end{corollary}

\begin{proof}
There are two constraints in this problem. The noise must discard a system, and the reference state must be a marginal of the state we prepare. For the first constraint we use the random phase flip in \eqref{eq:random-phase-flip}. We record the choice of unitary in a classical bit $E$ and then discard $E$. To meet the second, we adapt the flagging argument of \citet[Theorem~5]{BertaLemmWilde2015}. A second classical bit $X$ tells us which input we prepared. We choose the two inputs so that averaging over $X$ gives exactly the desired reference state.

\smallskip\noindent\textit{Recording the phase flip.}
Fix $n\ge4$ and write $\rho\coloneqq\widetilde\rho_n$, $\sigma\coloneqq\sigma_n$, and $\N\coloneqq\N_n$ for the example in Theorem~\ref{thm:faithful-counterexample}. Set $U\coloneqq P_0-P_L$. For any input state $\gamma$, let
\begin{equation}
\widehat\gamma_{EB}\coloneqq\tfrac12\ketbra00_E\otimes\gamma
+\tfrac12\ketbra11_E\otimes U\gamma U .
\label{eq:lifted-states}
\end{equation}
The marginal on $B$ is $\N(\gamma)$. Appending a uniformly random bit and applying a controlled unitary preserves relative entropy and fidelity between any two inputs. It also preserves strict positivity.

We check that recovering the bit has the same fidelity as recovering the original input. Set $\nu\coloneqq\N(\sigma)$ and $Y\coloneqq\nu^{-1/2}\N(\gamma)\nu^{-1/2}$. Both output states commute with $U$, so $UYU=Y$ and $\N^\dagger(Y)=Y$. Using the two blocks of $\widehat\sigma$ in the Petz formula gives
\begin{align}
\R_{\widehat\sigma,\Tr_E}(\N(\gamma))
&=\sqrt{\widehat\sigma}(I_E\otimes Y)\sqrt{\widehat\sigma}\label{eq:lifted-reconstruction}\\
&=\widehat{\sqrt\sigma Y\sqrt\sigma}
=\widehat{\R_{\sigma,\N}(\N(\gamma))}.
\label{eq:isometric-petz}
\end{align}
Consequently, both the loss of relative entropy and the recovery fidelity for the pair $\gamma,\sigma$ and channel $\N$ agree with those for $\widehat\gamma,\widehat\sigma$ and channel $\Tr_E$.

\smallskip\noindent\textit{Choosing the preparation probabilities.}
We want the input $\rho$ to occur with some positive probability $p$ while keeping the average input equal to $\sigma$. Let
\begin{equation}
h\coloneqq\lambda_{\min}(\sigma),\qquad
p\coloneqq\frac{h}{2n},\qquad
\theta\coloneqq\frac{\sigma-p\rho}{1-p}.
\label{eq:flag-probability}
\end{equation}
Since $\rho\le I$ and $\sigma\ge hI$, we have $\sigma-p\rho\ge(h-p)I>0$. Thus $\theta$ is a faithful state. Recording the preparation in $X$ gives the faithful state
\begin{equation}
\zeta_{XEB}\coloneqq (1-p)\ketbra00_X\otimes\widehat\theta_{EB}
+p\ketbra11_X\otimes\widehat\rho_{EB},
\qquad \zeta_{EB}=\widehat\sigma_{EB}.
\label{eq:cmi-flag}
\end{equation}
The marginal identity follows from $(1-p)\theta+p\rho=\sigma$ and linearity of \eqref{eq:lifted-states}.

\smallskip\noindent\textit{Bounding the loss and fidelity for one copy.}
Write $\delta(\gamma)\coloneqq\delta_{\sigma,\N}(\gamma)$. In each relative entropy in \eqref{eq:cmi-as-loss}, both arguments are block diagonal in $X$ with the same preparation probabilities. Expanding the logarithms gives an average of relative entropies because the logarithms of the probabilities cancel. Thus
\begin{equation}
I(E;X|B)_\zeta=(1-p)\delta(\theta)+p\delta(\rho).
\label{eq:flag-identity}
\end{equation}
We know from \eqref{eq:faithful-main-bounds} that $\delta(\rho)\le3(\ln n)/n$. The choice of $p$ in \eqref{eq:flag-probability} ensures that the other term in \eqref{eq:flag-identity} is small as well.

Indeed, write $\alpha_i,\ket{v_i}$ and $\beta_j,\ket{w_j}$ for the eigenvalues and orthonormal eigenvectors of $\theta$ and $\sigma$, respectively. Applying $\ln x\le x-1$ to each ratio $\alpha_i/\beta_j$ gives
\begin{align}
\delta(\theta)&\le\D(\theta\|\sigma)
=\sum_{i,j}\alpha_i|\langle v_i|w_j\rangle|^2\ln\frac{\alpha_i}{\beta_j}\label{eq:flag-basis}\\
&\le\Tr[\theta^2\sigma^{-1}]-1
=\Tr[(\theta-\sigma)^2\sigma^{-1}].
\label{eq:flag-chi}
\end{align}
The last equality follows by expanding the square and using cyclicity. Now $\theta-\sigma=p(\sigma-\rho)/(1-p)$, so
\begin{equation}
(1-p)\delta(\theta)
\le\frac{p^2}{1-p}\left(\Tr[\rho^2\sigma^{-1}]-1\right)
\le\frac{p^2}{(1-p)h}\le\frac pn .
\label{eq:flag-small}
\end{equation}
Here $\sigma^{-1}\le I/h$, $\Tr[\rho^2]\le1$, and $1-p\ge1/2$. Combining \eqref{eq:flag-identity} and \eqref{eq:flag-small} gives
\begin{equation}
I(E;X|B)_\zeta\le p\,\frac{3\ln n+1}{n}.
\label{eq:cmi-loss-flag}
\end{equation}

For the fidelity, observe that recovery leaves $X$ untouched. In the product of the square roots of $\zeta$ and its reconstruction, each block acquires the corresponding preparation probability. The trace norm adds over the blocks. By \eqref{eq:isometric-petz}, the root fidelity for the second block is $\sqrt{\widetilde F_n}$ from \eqref{eq:faithful-quantities}. Bounding the root fidelity for the first block by one, we obtain
\begin{equation}
\sqrt{F(\zeta,\tau_\zeta)}\le 1-p+p\sqrt{\widetilde F_n}
\le 1-p\left(1-\sqrt{3/n}\right).
\label{eq:cmi-block-fidelity}
\end{equation}

\smallskip\noindent\textit{Taking independent copies.}
The factor $p$ in \eqref{eq:cmi-loss-flag} and \eqref{eq:cmi-block-fidelity} can be very small. We take enough copies for the second preparation to occur many times on average. Set $m\coloneqq\lceil(\ln n)/p\rceil$ and $\omega^{(n)}\coloneqq\zeta^{\otimes m}$, grouping the copies of each system together. The marginal on $EB$ is $\widehat\sigma^{\otimes m}$. The Petz formula \eqref{eq:intro-petz} acts factor by factor, giving $\tau_{\omega^{(n)}}=\tau_\zeta^{\otimes m}$. Conditional mutual information adds and fidelity multiplies. Since $\ln n\le mp\le\ln n+p$, we conclude that
\begin{align}
I(E;X|B)_{\omega^{(n)}}&\le(\ln n+p)\frac{3\ln n+1}{n}\longrightarrow 0,\label{eq:cmi-tensor-information}\\
\sqrt{F(\omega^{(n)},\tau_{\omega^{(n)}})}
&\le \exp\!\left[-mp(1-\sqrt{3/n})\right]
\le n^{-(1-\sqrt{3/n})}\longrightarrow 0 .
\label{eq:cmi-tensor-bounds}
\end{align}
The normalized trace distance tends to one by \eqref{eq:fvdg}. Each product state is faithful and both $X$ and $E$ remain classical.
\end{proof}

Where does the error occur? The Petz channel restores the $EB$ marginal exactly because it is the reference state. It also restores the joint distribution of $X$ and $E$. Indeed, by \eqref{eq:lifted-states} and \eqref{eq:isometric-petz}, each bit of $E$ is uniform for either value of its preparation label, both before the loss and after recovery.

Although recovery restores the $EB$ and $XE$ marginals, it can change the correlations between $X$ and the memory $B$ that survived the loss. We can see the error by examining these two systems alone. After recovery, or on an independent preparation of the original state, read $X$ and select the first position with label one. If no such position exists, guess at random. Otherwise, measure $P_0$ on the corresponding system $B$ and choose the reconstruction if we observe level zero. Choose the original state otherwise. The labels have the same distribution under both hypotheses. Since the copies are independent, the earlier labels do not change the conditional state of the selected copy. By \eqref{eq:isometric-petz}, the conditional states on $B$ are $\N_n(\widetilde\rho_n)$ and $\N_n(\widetilde\tau_n)$. The channel $\N_n$ preserves the population of level zero, so \eqref{eq:population-witness} gives the following lower bound on the success probability for equal priors.
\begin{equation}
p_{\rm succ}\ge\tfrac12\left[1+\bigl(1-(1-p)^m\bigr)(1-1/n)L(a_n,t_n)\right]\longrightarrow1 .
\label{eq:flag-test}
\end{equation}
Here $(1-p)^m\le e^{-mp}\le1/n$. Only the final test reads $X$. The recovery channel acts on $B$ alone.

The construction uses two classical registers of $m$ bits each and a quantum system of dimension $(n+1)^m$. These dimensions grow rapidly. For instance, $h\le\bra n\sigma_n\ket n\le n^{-4n}$ by \eqref{eq:family-reference}, so the chosen copy number is at least $2n^{4n+1}\ln n$. This construction requires a growing lost register.

\section{Conclusion}\label{sec:conclusion}
\subsection{Summary}
In the example of Section~\ref{sec:construction}, the measurement leaves the pure target state unchanged. After Petz recovery, however, we can distinguish the recovered state almost perfectly from the original by repeating the measurement. Mixing a small amount of the reference state into the target makes both input states faithful. The noise now changes the target slightly, but the loss of relative entropy still tends to zero, and the same test still distinguishes the states with probability tending to one.

The number of distinct positive eigenvalues helps explain how this behavior is possible. If the sum $k$ in \eqref{eq:intro-count-k} stays bounded, the recovery fidelity must approach one as the loss of relative entropy approaches zero. Using a sharper estimate for sums of exponentials within Yang's approach \citep{Yang2026}, we proved that the infidelity is at most $k$ times the loss, including for states with kernels. Corollary~\ref{cor:order} shows that this coefficient is asymptotically optimal even though the examples used for the upper bound on $c_k(e)$ have pure targets.

For the faithful states of Theorem~\ref{thm:faithful-counterexample}, averaging the rotated Petz channels changes the limiting fidelity from zero to one. The choice also matters when a classical register is lost. In Corollary~\ref{cor:cmi}, the Petz channel restores the distribution of the missing register exactly. Yet the original and reconstructed joint states become almost perfectly distinguishable, even as the conditional mutual information vanishes.

\subsection{Future directions}
Where in the interval $[1/k,1/(k-2)]$ does the optimal coefficient $c_k(e)$ in \eqref{eq:optimal-coefficient} lie for each fixed $k\ge4$? Does the answer depend on which of the three errors in \eqref{eq:three-errors} we use? It would also be useful to distinguish the roles of $n_\rho$ and $n_{\N(\sigma)}$ more precisely.

How small can the condition number of the output reference state be for a prescribed loss and recovery error? Section~\ref{sec:range} gives a family with a smaller range of populations than the one in Theorem~\ref{thm:faithful-counterexample}, at the expense of slower convergence of the bounds. For an experiment, it would be useful to relate errors in state preparation and in the conditional unitaries in \eqref{eq:conditional-recovery} to the observed probabilities in \eqref{eq:population-decision}.

\Needspace{6\baselineskip}
\section*{AI assistance}
ChatGPT contributed to the development of the proofs and examples, the literature search, the writing, and the numerical and graphical checks. The manuscript underwent several rounds of internal review by AI assistants.

\begingroup
\fontsize{9.5}{10.8}\selectfont
\setlength{\bibsep}{1.5pt}
\interlinepenalty=10000

\endgroup

\appendix

\section{Numerical evaluation of the examples}\label{app:numerics}
The populations in the example of Table~\ref{tab:numerical-check} span forty orders of magnitude. In addition, \eqref{eq:output-entropy} shows that the loss can be small compared with either relative entropy. We describe how we calculated the numbers in the table and how to check the loss by a second method.

For the table, we formed the density operators in \eqref{eq:family-reference} and \eqref{eq:explicit-sequence}, applied the Petz formula \eqref{eq:intro-petz}, and used a Jacobi eigensolver with 155 decimal digits of working precision. For the pure target we evaluated the fidelity as the expectation of the recovered state in $\ket{\psi_n}$. For the faithful target we summed the square roots of the eigenvalues of $\sqrt{\widetilde\rho_n}\,\widetilde\tau_n\sqrt{\widetilde\rho_n}$ and squared the sum. In either case one half the sum of the absolute values of the eigenvalues of the difference of the states gives the normalized trace distance.

To check the pure-state loss independently, we used \eqref{eq:exact-loss-integral}. The substitution $s=e^u$ absorbs the factor $s$ in $\dd s=s\,\dd u$ into the square of the sum. With $q_j=t^j$ and $b=a/n$, the identity \eqref{eq:rescaled-profile} then gives
\begin{equation}
\delta_{n,a,t}=\frac{b}{n}\int_{\RR}
\frac{1}{1+e^u-H(e^u)}
\left(\sum_{j=1}^n\frac{1}{2\cosh((u-\ln q_j)/2)}\right)^2\dd u .
\label{eq:log-quadrature}
\end{equation}
The peaks are now equally spaced in $u$. We split the integral at the points $\ln q_j$ and used numerical quadrature on the resulting intervals. For the calculation with adaptive quadrature, we truncated the range to $[\ln q_n-50,50]$. These finite-precision computations serve as checks on the formulas. The proofs use the integral over the entire real line.

We generated Figure~\ref{fig:bounds} directly from the analytic bounds in its caption. We also compared \eqref{eq:flag-identity} and the block fidelity calculation leading to \eqref{eq:cmi-block-fidelity} with direct calculations for a single copy of \eqref{eq:cmi-flag} at moderate parameter values.


\begin{thebibliography}{22}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Lindblad(1975)]{Lindblad1975}
G{\"o}ran Lindblad.
\newblock Completely positive maps and entropy inequalities.
\newblock \emph{Communications in Mathematical Physics}, 40\penalty0
  (2):\penalty0 147--151, 1975.
\newblock \doi{10.1007/BF01609396}.

\bibitem[Uhlmann(1977)]{Uhlmann1977}
Armin Uhlmann.
\newblock Relative entropy and the {Wigner--Yanase--Dyson--Lieb} concavity in
  an interpolation theory.
\newblock \emph{Communications in Mathematical Physics}, 54\penalty0
  (1):\penalty0 21--32, 1977.
\newblock \doi{10.1007/BF01609834}.

\bibitem[Petz(1986)]{Petz1986}
D{\'e}nes Petz.
\newblock Sufficient subalgebras and the relative entropy of states of a von
  {Neumann} algebra.
\newblock \emph{Communications in Mathematical Physics}, 105\penalty0
  (1):\penalty0 123--131, 1986.
\newblock \doi{10.1007/BF01212345}.

\bibitem[Petz(1988)]{Petz1988}
D{\'e}nes Petz.
\newblock Sufficiency of channels over von {Neumann} algebras.
\newblock \emph{The Quarterly Journal of Mathematics}, 39\penalty0
  (1):\penalty0 97--108, 1988.
\newblock \doi{10.1093/qmath/39.1.97}.

\bibitem[Umegaki(1962)]{Umegaki1962}
Hisaharu Umegaki.
\newblock Conditional expectation in an operator algebra, {IV} (entropy and
  information).
\newblock \emph{Kodai Mathematical Seminar Reports}, 14\penalty0 (2):\penalty0
  59--85, 1962.
\newblock \doi{10.2996/kmj/1138844604}.

\bibitem[Uhlmann(1976)]{Uhlmann1976}
Armin Uhlmann.
\newblock The ``transition probability'' in the state space of a {$*$}-algebra.
\newblock \emph{Reports on Mathematical Physics}, 9\penalty0 (2):\penalty0
  273--279, 1976.
\newblock \doi{10.1016/0034-4877(76)90060-4}.

\bibitem[Fawzi and Renner(2015)]{FawziRenner2015}
Omar Fawzi and Renato Renner.
\newblock Quantum conditional mutual information and approximate {Markov}
  chains.
\newblock \emph{Communications in Mathematical Physics}, 340\penalty0
  (2):\penalty0 575--611, 2015.
\newblock \doi{10.1007/s00220-015-2466-x}.

\bibitem[Wilde(2015)]{Wilde2015}
Mark~M. Wilde.
\newblock Recoverability in quantum information theory.
\newblock \emph{Proceedings of the Royal Society A: Mathematical, Physical and
  Engineering Sciences}, 471\penalty0 (2182):\penalty0 20150338, 2015.
\newblock \doi{10.1098/rspa.2015.0338}.

\bibitem[Sutter et~al.(2016)Sutter, Tomamichel, and
  Harrow]{SutterTomamichelHarrow2016}
David Sutter, Marco Tomamichel, and Aram~W. Harrow.
\newblock Strengthened monotonicity of relative entropy via pinched {Petz}
  recovery map.
\newblock \emph{IEEE Transactions on Information Theory}, 62\penalty0
  (5):\penalty0 2907--2913, 2016.
\newblock \doi{10.1109/TIT.2016.2545680}.

\bibitem[Junge et~al.(2018)Junge, Renner, Sutter, Wilde, and
  Winter]{JungeEtAl2018}
Marius Junge, Renato Renner, David Sutter, Mark~M. Wilde, and Andreas Winter.
\newblock Universal recovery maps and approximate sufficiency of quantum
  relative entropy.
\newblock \emph{Annales Henri Poincar{\'e}}, 19\penalty0 (10):\penalty0
  2955--2978, 2018.
\newblock \doi{10.1007/s00023-018-0716-0}.

\bibitem[Sutter et~al.(2017)Sutter, Berta, and
  Tomamichel]{SutterBertaTomamichel2017}
David Sutter, Mario Berta, and Marco Tomamichel.
\newblock Multivariate trace inequalities.
\newblock \emph{Communications in Mathematical Physics}, 352\penalty0
  (1):\penalty0 37--58, 2017.
\newblock \doi{10.1007/s00220-016-2778-5}.

\bibitem[Seshadreesan et~al.(2015)Seshadreesan, Berta, and
  Wilde]{SeshadreesanBertaWilde2015}
Kaushik~P. Seshadreesan, Mario Berta, and Mark~M. Wilde.
\newblock {R\'enyi} squashed entanglement, discord, and relative entropy
  differences.
\newblock \emph{Journal of Physics A: Mathematical and Theoretical},
  48\penalty0 (39):\penalty0 395303, 2015.
\newblock \doi{10.1088/1751-8113/48/39/395303}.

\bibitem[Bhattacharya(2026)]{Bhattacharya2026}
Saptak Bhattacharya.
\newblock Approximate recoverability and the quantum data processing
  inequality.
\newblock \emph{Reviews in Mathematical Physics}, page 2650012, 2026.
\newblock \doi{10.1142/S0129055X26500121}.
\newblock URL \url{https://arxiv.org/abs/2309.02074v4}.

\bibitem[Berta et~al.(2015)Berta, Lemm, and Wilde]{BertaLemmWilde2015}
Mario Berta, Marius Lemm, and Mark~M. Wilde.
\newblock Monotonicity of quantum relative entropy and recoverability.
\newblock \emph{Quantum Information and Computation}, 15\penalty0
  (15--16):\penalty0 1333--1354, 2015.
\newblock \doi{10.26421/QIC15.15-16-5}.
\newblock URL \url{https://arxiv.org/abs/1412.4067v3}.

\bibitem[Carlen and Vershynina(2020)]{CarlenVershynina2020}
Eric~A. Carlen and Anna Vershynina.
\newblock Recovery map stability for the data processing inequality.
\newblock \emph{Journal of Physics A: Mathematical and Theoretical},
  53\penalty0 (3):\penalty0 035204, 2020.
\newblock \doi{10.1088/1751-8121/ab5ab7}.

\bibitem[Gao and Wilde(2021)]{GaoWilde2021}
Li~Gao and Mark~M. Wilde.
\newblock Recoverability for optimized quantum {$f$}-divergences.
\newblock \emph{Journal of Physics A: Mathematical and Theoretical},
  54\penalty0 (38):\penalty0 385302, 2021.
\newblock \doi{10.1088/1751-8121/ac1dc2}.

\bibitem[Yang(2026)]{Yang2026}
Tai-Hsuan Yang.
\newblock Quantum data processing equality, 2026.
\newblock URL \url{https://arxiv.org/abs/2609.33815v2}.
\newblock Version 2, 4 October 2026.

\bibitem[Fuchs and van~de Graaf(1999)]{FuchsVanDeGraaf1999}
Christopher~A. Fuchs and Jeroen van~de Graaf.
\newblock Cryptographic distinguishability measures for quantum-mechanical
  states.
\newblock \emph{IEEE Transactions on Information Theory}, 45\penalty0
  (4):\penalty0 1216--1227, 1999.
\newblock \doi{10.1109/18.761271}.

\bibitem[Rastegin(2006)]{Rastegin2006}
Alexey~E. Rastegin.
\newblock Sine distance for quantum states, 2006.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0602112}.

\bibitem[Widder(1961)]{Widder1961}
David~V. Widder.
\newblock Functions harmonic in a strip.
\newblock \emph{Proceedings of the American Mathematical Society}, 12\penalty0
  (1):\penalty0 67--72, 1961.
\newblock \doi{10.1090/S0002-9939-1961-0132838-8}.

\bibitem[{Quantum Information and Quantum Computation Open Problem
  Zoo}(2026)]{QIQCOP2026}
{Quantum Information and Quantum Computation Open Problem Zoo}.
\newblock Ordinary-{Petz} recovery bound for conditional mutual information,
  2026.
\newblock URL \url{https://qiqc-op.com/problem/op_87c77263c8bab523/}.
\newblock Progress reports and links to three-qubit counterexamples, updated 23
  November 2026.

\bibitem[Zhang(2026)]{Zhang2026}
Yuxuan Zhang.
\newblock A three-qubit counterexample to the ordinary {Petz} recovery bound.
\newblock Research note, 2026.
\newblock URL
  \url{https://yuxuanzhang1995.github.io/assets/pdf/agentic/petz-cmi.pdf}.
\newblock Dated 12 September 2026.

\end{thebibliography}
\end{document}